\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1.03in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,66,109}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{gridpoly}{Endpoint polynomial}
\newtheorem*{shortcase}{Logarithmic width}
\newcommand{\shift}{\mathbin{\triangle}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ket}[1]{|#1\rangle}
\usepackage{booktabs}
\hypersetup{pdfauthor={Tianhang Lu, Runtian Ren, Shengcai Liu, Ke Tang},
pdftitle={The Quantum Query Complexity of Disjunctive Normal Forms},
pdfsubject={Quantum query complexity, Boolean formulas and the general adversary method},bookmarksnumbered=true}
\title{\vspace{-1.4em}\textbf{The Quantum Query Complexity of\\ Disjunctive Normal Forms}}
\author{Tianhang Lu$^{\ast}$\qquad Runtian Ren$^{\ast}$\qquad Shengcai Liu$^{\dagger}$\qquad Ke Tang$^{\dagger}$\\[0.65em]
{\small Guangdong Provincial Key Laboratory of Brain-Inspired Intelligent Computation}\\
{\small Department of Computer Science and Engineering}\\
{\small Southern University of Science and Technology, Shenzhen 518055, China}\\
{\small \texttt{liusc3@sustech.edu.cn}, \texttt{tangk3@sustech.edu.cn}}\\[0.3em]
{\footnotesize $^{\ast}$Joint first authors.\qquad $^{\dagger}$Joint corresponding authors.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How does the number of terms in a disjunctive normal form (aka DNF) on \(n\) bits govern its bounded-error quantum query complexity? With at most \(n\) terms the worst-case complexity is \(n^{3/4-o(1)}\), yet every such formula can be evaluated in \(O(n^{3/4}/\sqrt{\log^* n})\) queries. This rules out the constant-factor lower bound conjectured by Bun, Kothari and Thaler. We also determine the threshold exponent for linear query complexity. Every DNF with at most \(n^{2+o(1)}\) terms has sublinear complexity. For every fixed \(\varepsilon>0\), a monotone DNF of logarithmic width with at most \(n^{2+\varepsilon}\) literal occurrences can require linear complexity. The upper bounds track false literals on negative inputs and satisfied terms on positive inputs. The lower bounds use overlapping linear tests with a common adversary in the Walsh basis. Applications include Boolean matrix product verification with a public factor and linear-size circuits of fixed depth.
\end{abstract}

\section{Introduction}
A disjunctive normal form (aka DNF) offers many ways to prove that its input is positive. Each term gives one such proof. When terms share variables, one query can help to check many proofs at once. How much does this sharing save, and how many terms does it take to force a quantum algorithm to make linearly many queries?

Let \(Q_2(f)\) denote bounded-error quantum query complexity and let
\[
 F(n,m)=\max\{Q_2(f): f\text{ has a DNF on }n\text{ bits with at most }m\text{ terms}\}.
\]
A DNF is a disjunction of terms, each a conjunction of literals. A monotone DNF uses only positive literals. The formula is public. We allow both signs, arbitrary widths and any number of occurrences of each variable. Childs, Kimmel and Kothari~\cite[Theorem~2]{CKK} give
\[
 F(n,m)=O\bigl(\min\{n,\sqrt n\,m^{1/4}\}\bigr).
\]
At \(m=n\) this gives \(O(n^{3/4})\). At \(m=n^2\) the bound first reaches the cost of reading all bits.

Bun, Kothari and Thaler~\cite[p.~9]{BKT} conjectured a matching \(\Omega(n^{3/4})\) lower bound for linear-size DNFs. On the same page they asked whether any polynomial-size DNF can require linearly many queries up to logarithmic factors. We resolve both questions. At linear size the exponent \(3/4\) is sharp, but the ratio to \(n^{3/4}\) tends to zero. At quadratic size the ratio to \(n\) also tends to zero, even if we allow a subpolynomial multiplicative increase in the number of terms. Every fixed positive increase in the exponent suffices for linear complexity.

\subsection{The bounds as a function of the term budget}
Write \(P=\sqrt n\,m^{1/4}\), \(s=\min\{\sqrt m,n/\sqrt m\}\), and \(L(m)=\sqrt{\log m\log\log m}\) for \(m\ge4\). We use base-two logarithms \(\log\) and natural logarithms \(\ln\). The iterated logarithm \(\log^*s\) counts applications of \(\ln\) until the result is at most one.

\begin{theorem}[Term budgets through quadratic size]\label{thm:main}
The following bounds hold.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item As \(s\to\infty\), \(F(n,m)=O(P/\sqrt{\log^*s})\).
\item For \(m\to\infty\) and \(m\le n^2\),
\[
 F(n,m)\ge P\,2^{-(1/2+o(1))L(m)} .
\]
The lower bound holds for monotone DNFs. The error in the exponent depends only on \(m\).
\end{enumerate}
\end{theorem}

For each fixed \(c>0\), taking \(m=\lfloor cn\rfloor\) gives
\begin{equation}\label{eq:linear}
 n^{3/4}2^{-(1/2+o(1))L(n)}
 \ \le\ F(n,\lfloor cn\rfloor)\
 \le\ O\!\left(\frac{n^{3/4}}{\sqrt{\log^* n}}\right).
\end{equation}
In particular no fixed polynomial improvement on \(n^{3/4}\) is possible. The distinction matters for the conjecture, which asks for a fixed positive multiple of \(n^{3/4}\). Childs, Kimmel and Kothari~\cite[Corollary~1]{CKK} obtained a lower bound of order \(n^{5/9}\) up to logarithmic factors.

At \(m=n^2\), the parameter \(s\) equals one. To decide whether the query cost can be linear we need an estimate that remains effective as \(m\) crosses \(n^2\). The width of a DNF is its largest term length. The occurrence count sums those lengths. A positive certificate fixes bits so that every completion is positive. Let \(C_1(f)\) denote the maximum, over positive inputs, of the minimum size of such a certificate.

\begin{theorem}[Threshold for linear query complexity]\label{thm:formula}
Consider DNFs on \(N\) input bits.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item For every fixed \(\varepsilon>0\) and every sufficiently large \(N\), some monotone DNF of width \(O_\varepsilon(\log N)\) with at most \(N^{2+\varepsilon}\) literal occurrences computes a function \(f\) with \(C_1(f)=\Theta_\varepsilon(\log N)\) and \(Q_2(f)=\Theta_\varepsilon(N)\).
\item Let \(m\) denote the number of terms, \(t=\ln N\) and \(z=\ln t+\ln(1+m/N^2)\). If \(z=o(t)\), then for arbitrary signs and widths,
\[
 Q_2(f)=O\!\left(N\left(\frac{z\ln(t/z)}{t}\right)^{3/2}\right)=o(N).
\]
In particular this holds for at most \(N^{2+o(1)}\) terms. For at most \(N^2(\ln N)^c\) terms with fixed \(c\ge0\), the bound is \(O_c(N(\ln\ln N)^3/(\ln N)^{3/2})\).
\end{enumerate}
\end{theorem}

Part~(i) answers Open Problem~1 of Bun, Kothari and Thaler~\cite{BKT} even with a linear bound and logarithmic width. Part~(ii) holds with only the term count bounded. The two statements locate the infimum exponent at two and exclude the endpoint. In comparison, Sherstov~\cite[Theorem~1.1]{Sherstov} obtains approximate degree \(\Omega_\eta(N^{1-\eta})\) for polynomial-size DNFs for each fixed \(\eta>0\). Our construction bounds quantum query complexity directly.

\paragraph{Reading the two theorems together.}
For each fixed \(0<\alpha<2\), substituting \(m=\lfloor n^\alpha\rfloor\) in Theorem~\ref{thm:main} gives the exponent \(1/2+\alpha/4\) and a vanishing ratio to that power of \(n\). At \(\alpha=2\) one needs the lower bound of Theorem~\ref{thm:main} and the upper bound of Theorem~\ref{thm:formula} together. For \(\alpha>2\) a fixed excess in Theorem~\ref{thm:formula}(i) gives the lower bound, and reading the input gives the upper bound.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Term budget \(m\) & \(F(n,m)\) & \(F(n,m)/\min\{n,\sqrt n\,m^{1/4}\}\)\\
\midrule
\(\lfloor n^\alpha\rfloor,\ 0<\alpha<2\) & \(n^{1/2+\alpha/4-o(1)}\) & \(o(1)\)\\
\(n^2\) & \(n^{1-o(1)}\) & \(o(1)\)\\
\(\lfloor n^\alpha\rfloor,\ \alpha>2\) & \(\Theta_\alpha(n)\) & \(\Theta_\alpha(1)\)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Consequences for verification and circuits}
Corollary~\ref{cor:product} transfers both sides of~\eqref{eq:linear} to Boolean matrix product verification. Given a public \(r\times r\) matrix \(A\), verifying \(A\bullet B=C\) with bit queries to both \(B\) and \(C\) costs \(O(r^{5/4}/\sqrt{\log^*\sqrt r})\) queries. A converse reduction gives a worst-case lower bound of \(r^{5/4-o(1)}\) even for a fixed all-ones target. When both factors are queried, Gilani, Le Gall and Zhou~\cite[Theorem~1.2]{BMPV} prove an \(\Omega(r^{5/4})\) lower bound for that target.

The construction underlying Theorem~\ref{thm:main}(ii) can also serve as the outer function in a circuit. Here we count gates, allowing unrestricted fan-out and any number of wires.

\begin{theorem}[Fixed depth]\label{thm:depth}
For every fixed integer \(d\ge1\) there are monotone circuits on \(n\) inputs of depth at most \(d\), with \(O_d(n)\) unbounded fan-in AND and OR gates, having
\[
 Q_2(f)\ \ge\ n^{1-2^{-d}}2^{-O_d(\sqrt{\log n\log\log n})}.
\]
In particular, at depth two there are monotone DNFs with \(O(n)\) terms and query complexity at least \(n^{3/4}2^{-O(\sqrt{\log n\log\log n})}\).
\end{theorem}

This matches the polynomial exponent of Bun, Kothari and Thaler~\cite[Theorem~3]{BKT}. The gate-merging argument of Childs, Kimmel and Kothari~\cite[Lemmas~3 and~4]{CKK} needs a hard outer function at quadratic size. Theorem~\ref{thm:formula}(ii) excludes linear complexity there. The loss in Theorem~\ref{thm:main}(ii) is small enough to preserve the exponent through each fixed number of compositions.

\subsection{Where sharing enters the proofs}
Place a bit at each point of a \(q\)-by-\(q\) affine plane over a field of prime order \(q\). Does some nonvertical line consist entirely of ones? The resulting DNF has \(q^2\) terms and \(q^3\) occurrences. Testing a line costs order \(\sqrt q\) queries, and searching over the \(q^2\) lines brings the bound to order \(q^{3/2}\), or \(n^{3/4}\) for \(n=q^2\). Two distinct lines share at most one point. Yet if the zeros form a vertical line, changing \emph{any} one of them opens \(q\) witnesses at once. A small pairwise intersection therefore need not mean that checking a negative input requires separate work for every term.

\paragraph{Negative inputs and the upper bound in Theorem~\ref{thm:main}.}
Think first of positive literals. A zero \emph{blocks} a term containing it. At a point \(p\), suppose the other blockers of the incident terms are the sets \(B_1,\ldots,B_h\). Sampling variables independently at rate \(1-z\) leaves an expected fraction
\[
                    h^{-1}\sum_{i=1}^h z^{|B_i|}
\]
of these sets untouched. The constant coefficient counts the fraction with no other blocker. On a negative input such a term proves that \(p\) is zero. In the plane example with a vertical line of zeros, the coefficient is one at each point on that line and zero elsewhere. Small samples give evaluations near one. We recover several low coefficients simultaneously by interpolation on a short interval.

The difficulty is concentration. If every \(B_i\) consists of the same single bit, the fraction has variance \(z(1-z)\) even when \(h\) is large. We collect frequent co-occurrences in small sets called cells. A common random prefix of cell answers makes the additional cells required by a particular witness inexpensive. Among the remaining occurrences we can control the variance by discarding a short list of strongly correlated neighbors at each center. The cost of obtaining the observations depends on the degrees of the variables. Omitting one interval of degrees makes each experiment affordable. A signed combination of such experiments reduces the worst error exponentially in the number of intervals.

The proof bounds an arbitrary feasible adversary matrix, whose entries can have either sign. The squared coordinates of a top right singular vector give a distribution on the negative inputs. Conditional on the observed bits we query variables sufficiently likely to be zero, paying by a drop in a potential. At termination the estimated low coefficients transfer mass from terms with a few blockers to terms with still fewer. Iterating this estimate at one accuracy scale reaches the impossible event of an unblocked term on a negative input. This is the step that permits order \(X^2\) degree intervals for a saving by a factor \(X\). Each interval adds bounded height to an exponential tower of sufficient input sizes.

We use the general adversary characterization of quantum queries~\cite{HLS,Reichardt}. The tree accounting is related to prediction-based algorithms~\cite{BT}, and the common prefix construction to learning graphs~\cite{BR}. The trees are witnesses for a norm bound. Their choice can depend on the matrix. The characterization converts the uniform norm bound into query complexity.

\paragraph{Overlapping tests and the two lower bounds.}
A hard instance must keep many tests difficult even when one bit belongs to several of them. Each test checks \(h\) independent binary linear equations on \(k\) bits. Expanding its accepting assignments costs \(k2^{k-h}\) occurrences. Making \(k-h\) small saves occurrences but restricts how far one can move a frequency in the Walsh basis without identifying two characters on the test.

Following the restricted-character construction of Belovs and \v{S}palek~\cite{BS} and related work on orthogonal arrays and certificate structures~\cite{Sp,BR}, we assign weights to tests at each frequency. Our earlier Hamiltonicity work~\cite{tour} placed tests on induced matchings. Here we choose random supports directly. A local cutoff for each test can change many weights at once. We instead let a frequency acquire extra coordinates at a fixed price. Making one coordinate free can save at most that price. Integrating over cutoffs then controls the total change across all tests. With fixed parameters this gives a linear lower bound. Balancing the number of tests against the cost of their expansion gives a hard function on about \(\sqrt m\) bits, which we extend to \(n\) bits by substitution.

\paragraph{Positive inputs and the upper bound in Theorem~\ref{thm:formula}.}
Near quadratic size there is too little room to separate the degrees as in the first upper bound. We instead choose a satisfied term for each positive input. A low-degree polynomial suppresses negative inputs according to how many literals of that term they violate. For long terms, we need stronger suppression on variables shared by many witnesses. The distribution of chosen terms supplies a way to pay for examining these variables. After lifting signs, each observed zero eliminates all witnesses containing the queried variable, and a truncated entropy measures the aggregate change.

\paragraph{Guide to the proofs.}
After the common tools in Section~\ref{sec:matrix}, the three arguments can be read independently. The two lower bounds share the same construction. Section~\ref{sec:apps} gives the applications, and Section~\ref{sec:questions} relates the remaining gaps at linear and quadratic size.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Sections & Main estimate\\
\midrule
Theorem~\ref{thm:main}(i) & \ref{sec:degree}--\ref{sec:search} & Distribution of blocker counts\\
Theorem~\ref{thm:formula}(i) & \ref{sec:source} & Total change in test weights\\
Theorem~\ref{thm:main}(ii) & \ref{sec:source}--\ref{sec:circuit} & Expansion cost per test\\
Theorem~\ref{thm:formula}(ii) & \ref{sec:upper} & Entropy of witness labels\\
Corollary~\ref{cor:product} and Theorem~\ref{thm:depth} & \ref{sec:product}--\ref{sec:fixed} & Composition on disjoint inputs\\
\bottomrule
\end{tabular}
\end{center}

\section{Common tools for upper and lower bounds}\label{sec:matrix}
A query maps \(\ket{i,b}\) to \(\ket{i,b\oplus x_i}\), including on superpositions. All input-independent operations are free. We minimize the worst-case number of queries subject to error at most \(1/3\) on every input. We may delete repeated literals within a term and remove contradictory terms. An empty term or an empty disjunction gives a constant function.

\paragraph{Signs and restrictions.}
Replacing each sign of a variable by a separate positive variable gives a monotone DNF on \(2n\) inputs with unchanged term and occurrence counts~\cite[Lemma~3]{CKK}. Restriction to complementary pairs recovers the original formula. A query on these pairs is simulated coherently by one original query and a public answer flip. Thus an upper bound for the lift applies to the signed formula and a lower bound for the signed formula applies to the lift.

\subsection{Feasible matrices}
For a nonconstant Boolean function on a domain \(\mathcal D\subseteq\{0,1\}^n\), take a real matrix \(\Gamma\) with positive inputs as rows and negative inputs as columns. Write \(\Delta_i[x,y]=\ind[x_i\ne y_i]\). Call \(\Gamma\) feasible if \(\norm{\Gamma\circ\Delta_i}\le1\) for every \(i\), using the spectral norm and entrywise product. The general adversary characterization~\cite{HLS,Reichardt}, in particular \cite[Theorem~1.3]{Reichardt}, gives
\begin{equation}\label{eq:adv}
 Q_2(f)=\Theta\bigl(\max\{\norm\Gamma:\Gamma\text{ feasible}\}\bigr).
\end{equation}
The symmetric form places the matrix and its transpose in opposite off-diagonal blocks. Row and column restrictions preserve feasibility. Multiplying entrywise by an equality test on any fixed list of answers is contractive, since the surviving matrix is block diagonal by answer list.

\paragraph{Repeated labels.} For lower bounds we may use several rows for one positive input~\cite[Definition~6 and Theorem~7]{BS}. Choose a unit right vector \(v\) attaining the norm of the repeated-label matrix \(\Gamma\). In each group labeled \(x\), take the inner product with the unit direction of \((\Gamma v)_x\), choosing any unit vector for a zero group. The resulting map \(W\) has norm one and preserves \(\|\Gamma v\|\). Since bit answers are constant within a group,
\[
 (W\Gamma)\circ\Delta_i=W(\Gamma\circ\Delta_i)
\]
with the corresponding label sets on either side. Thus compression preserves the objective and cannot increase any masked norm.

\paragraph{First violation.}
For upper bounds fix a feasible matrix \(G\) or a restriction of one. Each positive row \(x\) can choose a satisfied term \(j\), called its witness. Every negative column \(y\) must violate at least one literal of that term.
Let \(S_j\) denote its support. Write \(G_j\) for that row group and \(k_j=|S_j|\). Partition the columns by the first violated literal of \(j\). Each piece is a restriction of \(G\circ\Delta_i\) for that literal, with norm at most one. Horizontal concatenation gives \(\|G_j\|\le\sqrt{k_j}\). More generally, on columns violating some literal in \(D_j\subseteq S_j\) the bound is \(\sqrt{|D_j|}\). Stacking row groups adds their squared norm bounds.

In particular, a family of witnesses of total length \(S\) contributes at most \(\sqrt S\) to the norm. This estimate remains valid after restricting to a common list of bit answers and removing verified true literals. Other terms may be discarded as long as every retained row still has a witness.

\subsection{Splitting on common answers}
\begin{lemma}\label{lem:tree}
Fix a deterministic bit-query tree. In each phase \(i\), suppose every path uses at most \(T_i\) queries and makes at most \(G_i\) mistakes against fixed predictions at its nodes. The submatrix entries whose row and column reach different leaves, with all other entries set to zero, have norm at most \(2\sum_i\sqrt{T_iG_i}\) for any feasible matrix. The remaining equal-leaf matrix has norm at most the maximum norm on a single leaf.
\end{lemma}
\begin{proof}
Each separated pair first disagrees at a unique node. At a node \(v\) each of the two cross blocks is a restriction of the corresponding bit mask. For unit test vectors \(a,b\), let \(a_{v,+},a_{v,-}\) denote the restrictions to rows reaching \(v\) and following the predicted or unpredicted edge. Define \(b_{v,\pm}\) likewise. In phase \(i\) the absolute contribution is at most
\[
 \sum_{v\text{ in phase }i}
 \bigl(\norm{a_{v,+}}\norm{b_{v,-}}+\norm{a_{v,-}}\norm{b_{v,+}}\bigr)
 \le 2\sqrt{T_iG_i}.
\]
Indeed the sums of squared restricted norms are bounded by \(T_i\) and \(G_i\) by counting visits along each path. Equal-leaf entries form disjoint diagonal blocks.
\end{proof}

Call \(2\sqrt{TG}\) the charge of a phase with these bounds. In the prediction trees below we predict one. To list the zeros in \(s\) specified positions up to a cap \(b\), read them in order, stopping at the \((b+1)\)-st zero. The charge is at most \(2\sqrt{s(b+1)}\). The tree may repeat queries. The proof also applies with other splits interspersed, provided we charge each separated pair only at its first disagreement. The visit counts for a phase use only the nodes of that phase.

\begin{lemma}[Width reduction]\label{lem:width}
Fix a positive integer \(m\). For a monotone DNF on \(n\) inputs with at most \(m\) terms, let \(W\ge1\) and \(K>0\). There is a tree with at most \(n\) queries and at most
\[
 g=1+(2n/W)\ln(1+mW/K)
\]
mistakes per path. At every leaf the terms of remaining width greater than \(W\) have total length at most \(K\). Thus we may reduce to blocks in which all witnesses have width at most \(W\) at additive cost at most \(2\sqrt{ng}+\sqrt K\), which is
\begin{equation}\label{eq:long}
 O\left(\sqrt n+n\sqrt{\ln(1+mW/K)/W}+\sqrt K\right).
\end{equation}
\end{lemma}
\begin{proof}
Remove false terms and true literals as answers arrive. Let \(S\) denote total length over terms of width greater than \(W\). While \(S>K\), query the bit maximizing incident total length among these terms. Predict one. A zero decreases \(S\) by at least \(\sum_{j:\,k_j>W}k_j^2/n\ge(WS+S^2/m)/(2n)\), where lengths are current. For \(\Psi(S)=\ln(1+mW/S)\), the magnitude of the derivative is \(mW/(S(S+mW))\), which increases as \(S\) decreases. Thus a mistake leaving \(S>K\) raises \(\Psi\) by at least
\[
 \frac{mW}{S(S+mW)}\cdot\frac{WS+S^2/m}{2n}=\frac{W}{2n}.
\] Correct answers cannot decrease the potential while \(S>0\). Since the potential starts nonnegative, there are at most \(g-1\) mistakes before the last one.

Apply Lemma~\ref{lem:tree} to charge the separated pairs. In each common leaf set aside rows satisfying a remaining long term. Their block has norm at most \(\sqrt K\) by first violation. Every other positive row retains a short witness, and every column falsifies every surviving term. The equal-leaf blocks form a direct sum.
\end{proof}

The two upper bounds use different parts of this reduction. Below quadratic size we continue the tree to control degrees. Near the threshold we instead measure incidence by the mass of the rows choosing a term.

\section{Shared blockers and the degree reduction}\label{sec:degree}
We begin the proof of Theorem~\ref{thm:main}(i). Put \(q=\sqrt m\), \(d=n/q\) and \(P=q\sqrt d\), so \(s=\min\{q,d\}\). These parameters may be real. Round count caps up unless stated otherwise. A cap enforced by stopping at the first excess allows one extra mistake.

If a term has many false literals then a small sample is likely to expose one. The difficult terms have few false literals, and many of them may be blocked by the same bit. We first show how to use a small number of additional observations chosen separately for each witness without paying their full cost for every witness. We then specify which variables deserve that extra work.

\subsection{Comparing witnesses through a common prefix}
Consider a leaf block obtained by restricting a feasible matrix. Suppose every positive row has a witness among a common family of monotone terms of width at most \(Cd\), and each negative column falsifies every term. Each term \(j\) has a designated subset \(L_j\) of its variables. There are also \(M=O(q)\) public sets of variables, called cells, each of size \(O(d)\). Its answer is the set of all its zeros if there are at most \(B\) of them, and an overflow symbol otherwise. Each term specifies at most \(w\) cells, with index set \(H_j\). A column passes the tests of \(j\) when it is one throughout \(L_j\) and no answer on \(H_j\) reports a zero in \(j\). Overflow reports no zero. The constants \(C,B,w\) and the size constants are independent of \(q,d\).

\begin{lemma}\label{lem:leaf}
Restrict the matrix to the retained columns. Suppose \(\sum_j |L_j|\le\alpha q^2d\), and each retained negative column passes the tests of at most \(\beta q^2\) terms. The norm at the leaf is at most
\[
 (\sqrt\alpha+\sqrt{C\beta})P+o(P)\qquad(q,d\to\infty).
\]
\end{lemma}
\begin{proof}
Let \(G\) denote the matrix at the leaf after the stated column restriction. In the estimates below a term's row group can use a different set of columns from another group. Within a group every mask left after testing a cell prefix is the same equality restriction on all its rows. This order is essential for a signed matrix. For cell \(i\) let \(D_i\) test unequal cell answers. Then \(\norm{G\circ D_i}=O(\sqrt d)\). Indeed, each bit mask of \(G\circ D_i\) has norm at most two, by subtracting the restriction to equal answers from the original bit mask. The capped scan for the cell has \(O(d)\) queries and at most \(B+1\) mistakes. Pairs reaching a common leaf have zero entries in \(G\circ D_i\), so Lemma~\ref{lem:tree} applies after scaling by \(1/2\).

Assign each row \(x\) to a satisfied term \(j(x)\). Start with a common uniformly random ordered sample of \(r\) distinct cells, then append the missing cells of \(H_{j(x)}\) in order of index. For a set \(A\) of cell indices and \(i\notin A\), let \(p_x(A,i)\) denote the probability that the first \(|A|\) cells form \(A\) and the next cell is \(i\). Write \(E_A\) for equality of the answers on \(A\). Splitting at the first unequal answer gives
\[
 G=\sum_{A,i}\operatorname{diag}_x(p_x(A,i))(G\circ E_A\circ D_i)
   +\E_S[R_S],\qquad
 R_S[x,y]=G[x,y]E_{S\cup H_{j(x)}}[x,y],
\]
where \(S\) is the initial sample set. In particular, the equality check on the sampled prefix is retained.

For each level \(t=|A|\), let \(D\) bound the number of pairs \((A,i)\) and \(p\) bound their individual probabilities. The contribution in norm is at most \(O(\sqrt d)\sqrt{Dp}\). Indeed, testing against unit vectors \(a,b\) and using the cell mask bound leaves the factor
\[
 \sum_{A,i:\,|A|=t}\left(\sum_x a_x^2 p_x(A,i)^2\right)^{1/2}
 \le\left(D\sum_x a_x^2\sum_{A,i:\,|A|=t}p_x(A,i)^2\right)^{1/2}
 \le\sqrt{Dp}.
\]
At the first \(r\) levels the pair is uniform, so \(Dp=1\) with the exact count and probability. At level \(r+\ell<M\), \(0\le\ell<w\), there are at most \(M\binom M{r+\ell}\) pairs. For any row the initial set must result from deleting \(\ell\) required cells from \(A\), so \(p\le\binom w\ell/\binom Mr\). For each completion level,
\[
 Dp\le M\binom w\ell\frac{\binom M{r+\ell}}{\binom Mr}
 \le M\,2^w(M/r)^\ell\le M(2M/r)^w .
\]
Thus the first sum has norm
\[
 O(\sqrt d)\left(r+w\sqrt M(2M/r)^{w/2}\right)=o(P)
\]
for \(w,M\ge1\) and \(r=\min\{M,\lceil q^{1-1/(2w)}\rceil\}\). If \(r=M\) there is no completion cost. Otherwise the second term in parentheses is \(O_w(q^{3/4})\), allowing dependence on the cell count constant. With zero cells or \(w=0\) omit the sampling.

For fixed \(S\), restrict \(R_S\) to the rows assigned to term \(j\). Here the equality mask is fixed. First consider columns with a zero in \(L_j\). Partition them by their first such zero. Each piece has norm at most one by feasibility and equality contraction. Horizontal concatenation costs at most \(\sqrt{|L_j|}\) by Cauchy--Schwarz. Stacking these row groups costs at most \(\sqrt{\sum_j |L_j|}\).

Every other nonzero entry is on a column passing both tests for \(j\), since the row satisfies \(j\) and its specified cell answers agree. Restrict the columns of this group to the passing set \(Y_j\). Partitioning by the first zero in the entire term gives norm at most \(\sqrt{Cd}\). Therefore on a unit vector \(v\) the sum of squared output norms is at most
\(Cd\sum_j\norm{v|_{Y_j}}^2\le Cd\beta q^2\).
Adding the bounds and averaging over \(S\) proves the lemma. In particular, when testing the matrix on a specified unit column vector \(v\), the same bound on the output norm holds under the weaker hypothesis
\[
                 \sum_j\sum_{y\in Y_j}|v_y|^2\le\beta q^2.
\]
Only the last step used the pass count. The vector version will let us use an expectation over columns in Section~\ref{sec:search}.
\end{proof}

More explicitly, for cells of size at most \(S\) and answer cap \(B\), the additive cost hidden in \(o(P)\) is at most
\begin{equation}\label{eq:cell}
 4\sqrt{S(B+1)}\left(r+w\sqrt M(2M/r)^{w/2}\right),
\end{equation}
using any \(1\le r\le M\), with no second term for \(r=M\). This follows from the capped scan after scaling and applies to growing parameters as well.

\subsection{Induction on the term budget}
For the moment take a monotone DNF. Define \(g_U(p)\) to be the number of terms of a family \(U\) containing \(p\). Throughout the proof fix a large real \(X\) and put
\[
 \epsilon=X^{-1},\quad C=1024X^2\ln X,\quad
 \alpha_0=X^{-2},\quad \beta=X^{-2}/C .
\]
Our target scale is \(P/X\). For a sufficiently large threshold \(Q=Q(X)\), we will bound the norm of every feasible matrix by
\begin{equation}\label{eq:posteriorgoal}
 M P\bigl(X^{-1}+(Q/q)^{1/4}\bigr)
 \qquad (d\ge Q)
\end{equation}
with \(M\) absolute. We induct on the positive integer term budget \(m\) at fixed \(n,X\). The empty family has no positive rows. The second summand allows us to treat small subproblems by the ordinary \(O(P)\) bound. The inductive assertion includes any submatrix on positive and negative inputs of the disjunction. Extend by zero rows and columns to see this, keeping the same ambient \(n\) even when only a few variables occur. We will arrange \(\log^* Q=O(X^2)\).

\subsection{Reducing width and degree}
Apply the tree of Lemma~\ref{lem:width} with \(W=Cd\) and \(K=\epsilon^2P^2\), calling terms of remaining length greater than \(Cd\) wide. The mistake bound becomes \(1+(2q/C)\ln(1+C/\epsilon^2)\). Before setting aside the wide terms, continue querying any variable in more than \(Cq\) remaining terms. A zero eliminates more than \(Cq\) terms, so this costs at most \(q/C\) additional mistakes. The total length of wide terms cannot increase. The combined path uses at most \(n\) queries since verified literals are removed. For large \(X\) and \(q\ge X^4\) its charge is at most
\[
 2\sqrt{n\bigl(1+(2q/C)\ln(1+C/\epsilon^2)+q/C\bigr)}
 \le\epsilon P.
\]

On a common leaf set aside rows satisfying any remaining wide term. By the first-zero partition their block costs at most \(\epsilon P\). On other positive rows there is a satisfied narrow term. Retain only the narrow family. Every term has width at most \(Cd\) and every variable has degree at most \(Cq\), where degree counts the terms containing a variable. In all further trees keep each retained term unchanged until it is deleted by a verified zero. A positive row retains its witness along its path.

For \(q\le Q\) take \(C=1\) and \(\epsilon=1\) just in this initial tree. Its charge is \(O(\sqrt{nq})=O(P)\), and the wide and narrow parts each have length at most \(P^2\) at a leaf. This proves the base case by the first-zero partition. Henceforth \(q>Q\ge X^4\) and we use the original \(C,\epsilon\). All implicit constants in the induction are independent of \(X,q,d\). We use the explicit estimate~\eqref{eq:cell} when the cell parameters depend on \(X\).
\subsection{Selecting columns}
Restrict the matrix to any nonempty block \(G\) of remaining rows and columns with positive norm. Fix unit singular vectors \(u,v\) with \(G^\top u=\|G\|v\).
Write \(\mu,\nu\) for the squared masses of \(u,v\) at a common node. The posterior at the node assigns mass \(v_y^2/\nu\) to each remaining column \(y\). We may discard columns at a node. If the final retained set \(Y'\) has mass at least \(1/2\), then
\[
 u^\top G\Pi_{Y'}v=\|G\|\sum_{y\in Y'}v_y^2\ge\|G\|/2 .
\]
We bound this single projected pairing throughout the tree. Each retained row--column pair that separates has a unique first split. Its entry occurs in one of the two cross blocks there. Bounding these blocks with the current restricted vector norms is valid since further projection onto \(Y'\) can only decrease the column vector norms. Thus Lemma~\ref{lem:tree} applies to any ordinary bit phase, with the other splits interleaved. A node with \(\mu\nu=0\) can terminate keeping all its remaining columns since its common block contributes zero.

Random observations with failure probability at most \(p\) on each fixed column can be made deterministic at their starting node by averaging, losing at most a \(p\) fraction of its current column mass. For each seed the bad columns are defined using the ideal experiment. Delete them from the continuing blocks for analysis, without branching on their identities. Fix the seed at the start of the observation, before following its outcomes. At any node, with its currently surviving columns, the split is common to every row and column there. A deleted column is never routed down a new branch. A column removed later has coefficient zero even at earlier splits in the final bilinear form. The upper bounds on those splits use the original masses there.

\subsection{Freezing the degree intervals}
The next samples leave few zeros at every threshold. This will let us inspect a variable sample at a cost controlled by the \emph{number of zeros} there.

For a fixed \(\alpha\in(0,1)\) and rate \(r\in(0,1)\), draw \(\lceil rn\rceil\) independent uniform addresses with replacement. Query one only when its current degree among surviving terms is at least \(\alpha q\). Delete all terms containing a queried zero. There are at most \(q/\alpha\) mistakes, so the charge is at most \(2\sqrt{r/\alpha}\,P+o(P)\).

On any fixed input, let \(Z_t\) count zeros of degree at least \(\alpha q\) after \(t\) draws. The count is nonincreasing. Given the past, the chance of a mistake at draw \(t+1\) is \(Z_t/n\). Summing expectations and using the mistake bound gives
\[
 \E[Z_{\lceil rn\rceil}]\le q/(r\alpha).
\]
The bound holds conditionally on every previous phase. Subsequent deletions only decrease the count at this threshold.

Use \(D=\lceil X^2\rceil\), \(A=2^{24}\), \(\omega=\exp(-10^4AD)\) and
\[
 J=\lceil\log_2(1+8C/\omega)\rceil=O(D).
\]
For \(i=0,\ldots,J\) apply the preceding procedure at decreasing thresholds \(\alpha_i q\) with
\[
 r_i=\alpha_i\epsilon^2\,2^{-2i-6},\qquad
 K_i=2^{i+6}/(r_i\alpha_i),\qquad K=K_0=4096X^6.
\]
The total charge is at most \(\epsilon P\) plus rounding errors. Keep the columns satisfying the final zero bounds \(K_iq\) at every threshold. Markov's inequality and a union bound lose mass at most \(\sum_{i\ge0}2^{-i-6}=1/32\). Apply the averaging argument to the joint draw of these samples. Choose all thresholds in advance by the recursion in Section~\ref{sec:batch}. To compute \(\alpha_{i+1}\), the recursion uses \(\alpha_i\) and quantities already determined. None of the thresholds depends on the outcomes of the samples.

Freeze the remaining family \(U_0\) and degrees \(g_p=g_{U_0}(p)\). These give the sets
\[
 H=\{p:g_p\ge\alpha_0q\},\quad
 I_i=\{p:\alpha_{i+1}q\le g_p<\alpha_iq\}\quad(0\le i<J),
 \qquad V_*=\{p:g_p<\alpha_J q\}.
\]
For each surviving column, \(H\cup\bigcup_{l<i}I_l\) contains at most \(K_iq\) zeros. We keep these original intervals even when deletions reduce the current degrees.

\section{Estimating a distribution of blocker counts}\label{sec:batch}
We now describe a batch of observations. The subsequent search uses only their scores. Each period of search, called an epoch, measures scores on the family present at its start.

\subsection{Which occurrences to count}
An epoch starts with surviving terms \(U\). Set \(a_p=g_U(p)/q\) and \(H'=\{p:a_p\ge X^{-2}\}\subseteq H\). For \(p\in H'\) put
\[
 L_p=1+\left\lceil\max\{0,\ln(1/a_p)\}\right\rceil .
\]
A term \(j\in U\) is eligible when \(w_j=d^{-1}\sum_{p\in j\cap H'}1/a_p\le A\). The number of ineligible terms is at most \(q^2/A\) since
\[
 \sum_{j\in U}w_j=d^{-1}\sum_{p\in H'}g_U(p)/a_p\le q^2 .
\]
Use eligible terms for observations, and retain the whole family for the degree counts and deletions. Compute heavy and light occurrences in \(H'\) from \(U\), with parameters specified below. 

Write \(J_p\) for the set of terms of \(U\) containing \(p\), and \(c_{ps}=|J_p\cap J_s|\), including \(c_{pp}=|J_p|\). Given constants \(\eta,\delta>0\), an occurrence \(p\in j\) with \(p\in H^\prime\) is \emph{heavy} if at least \(\delta d\) variables \(s\in j\) have \(c_{ps}\ge\eta q\). Otherwise it is \emph{light}. This classification refers to individual occurrences and is frozen.

For \(p\in H'\) let \(T_p\) denote its eligible light terms. Call \(s\notin V_*\cup\{p\}\) a strong neighbor of \(p\) if \(|J_s\cap T_p|\ge\xi q\). These sets are frozen throughout the observations.
\begin{lemma}\label{lem:strong}
With \(\eta=\xi^2/(2C)\), each \(s\) is strong for at most \(2C^2\delta d/\xi^2\) variables \(p\).
\end{lemma}
\begin{proof}
Let \(A\) denote the set of these variables. Put \(A_j=\{p\in A:j\in T_p\}\). If \(A\ne\varnothing\), then
\[
 \frac{|A|^2\xi^2q}{C}
 \le\sum_{j\in J_s}|A_j|^2
 \le |A|Cq\delta d+\eta q|A|^2 .
\]
The first inequality uses \(\sum_{j\in J_s}|A_j|\ge |A|\xi q\). On the right count ordered pairs in \(A_j\), including equal pairs. For fixed \(p\in A_j\), fewer than \(\delta d\) partners have codegree at least \(\eta q\), by lightness. Every other pair occurs together fewer than \(\eta q\) times. Rearranging proves the claim.
\end{proof}

A clean term has zeros only at light occurrences in \(H'\). Its weight is the sum of \(L_p\) over its zeros. In forming a score we first remove its center, retaining all other occurrence classifications.

For \(p\in H'\) and \(0\le k<D\), let \(S_{p,k}(y)\) count eligible terms in which \(p\) is light and which, with \(p\) removed, are clean of weight at most \(k\). 
\begin{lemma}\label{lem:scores}
Suppose \(q,d\ge Q(X)\), and fix a common node with the frozen intervals and column bounds of Section~\ref{sec:degree}. Let \(U\subseteq U_0\) denote the surviving family and fix the current distribution on the remaining negative columns. There is a deterministic batch at this node, with samples fixed before any answers in the batch, computing public scores \(\widehat S_{p,k}\in[0,Cq]\) with the following simultaneous guarantees on each retained column.
\begin{align*}
 y_p=0:\quad &S_{p,k}\le\widehat S_{p,k}+\omega q
       &&\text{except for at most \(\omega q\) zeros},\\
 y_p=1:\quad &\widehat S_{p,k}\le S_{p,k}+\omega q
       &&\text{except for at most \(\omega n\) ones}.
\end{align*}
For this fixed batch the scores depend only on the answers at the resulting leaf. For each column one exceptional set on each side suffices for all \(k\). The batch costs \(O(\omega^6 P/X)\) and loses at most an \(\omega^6\) fraction of the current column mass. 
\end{lemma}
The exceptional sets may vary between columns. The two inequalities have opposite directions. Overestimating the true score of a zero is harmless. For a one we must control how much we overestimate.

\subsection{Two estimates for the observations}
We first express an observation that is hard to make directly as a signed average of affordable experiments. Let \(S\subseteq\{0,\ldots,J-1\}\) denote the intervals containing blockers. For each nonempty set \(R\) of intervals, omitting \(R\) gives the test \(\ind[S\subseteq R]\). Put
\[
 c_R=\frac{(-1)^{|R|+1}2^{J-|R|}}{2^J-1},\qquad
 L=\sum_{R\ne\varnothing}|c_R|=\frac{3^J-2^J}{2^J-1}.
\]
The binomial theorem gives
\begin{equation}\label{eq:bands}
 e(S)=\sum_{\varnothing\ne R\supseteq S} c_R
 =\begin{cases}
 1&S=\varnothing,\\
 (-1)^{|S|+1}/(2^J-1)&S\ne\varnothing.
 \end{cases}
\end{equation}
For example, with two intervals we give weight \(2/3\) to each single omission and \(-1/3\) to omitting both. This error is optimal for linear combinations of these tests normalized at the empty set. Indeed every such combination satisfies \(\sum_S(-1)^{|S|}e(S)=0\), since each available \(R\) is nonempty. Thus the largest error away from the empty set is at least \(1/(2^J-1)\).

Next consider any univariate polynomial with nonnegative coefficients of sum at most \(C\). We want all its coefficient sums through degrees \(k<D\) from values near one. For a tolerance \(v\in(0,1)\), coefficient mass at most \(C\ge1\), and sampling rate \(\rho\in(0,1)\), put
\begin{equation}\label{eq:rategrid}
 \tau=\rho/(D+1),\quad u=v2^{-D-2},\quad
 N=\left\lceil(12/\tau)\ln(3C/u)\right\rceil,\quad
 \theta=\frac{u}{2N(4N/\tau)^N}.
\end{equation}
Take \(N\) equally spaced nodes of \([1-\tau,1-\tau/2]\), including its endpoints. Every threshold \(1-z^l\) with \(1\le l\le D+1\) at these nodes is at most \(\rho\). Any two candidates agreeing with all data to accuracy \(\theta\) have a difference \(f\) of modulus at most \(2C\) on the unit disk. Its Lagrange interpolant at the nodes has modulus at most \(u\) there, by the spacing \(\tau/(2(N-1))\) and the bound two on each numerator factor. Divide the interpolation residual by the product of the factors \((z-r)/(1-rz)\) over the nodes \(r\). The quotient has removable singularities and modulus at most \(3C\) on the disk by the maximum modulus principle. On \(|z|=1/2\) each factor has squared modulus at most \(1-\tau/6\). Indeed \(1-|(z-r)/(1-rz)|^2=(1-r^2)(1-|z|^2)/|1-rz|^2\ge\tau/6\). Thus \(|f(z)|\le u+3C e^{-N\tau/12}\le2u\) there. Cauchy's estimate bounds the sum of absolute coefficient differences for degrees below \(D\) by \(2^{D+1}u<v\).

A candidate is compatible if its values at all nodes are within \(\theta\) of the observations. Choose one compatible polynomial for all cutoffs and use zero if none exists. In this application the degree is at most \((D+1)\lceil Cd\rceil\), and coefficients are multiples of \(1/q\), so finite search suffices.

\subsection{Implementing one batch}
Write \(B_*=2^J-1\) and let \(L\) denote the sum of absolute omission coefficients in \eqref{eq:bands}. Set
\[
 \kappa=\omega^{12}/B_*,\quad R=1/\kappa,\quad
 v_*=\omega/(8L),\quad e_*=\omega^{16}/B_* .
\]
For \(i=0,\ldots,J-1\) in order, take \(\rho_i=\kappa/\sqrt{K_i}\). Use \eqref{eq:rategrid} with \(D,C,v_*,\rho_i\), giving \(N_i,\theta_i\), and put
\[
 A_i=\left\lceil4CN_i/(e_*\theta_i^2)\right\rceil,\qquad
 \xi_i=e_*\theta_i^2/(4CN_i),\qquad
 \alpha_{i+1}=\frac14\min\{\alpha_i,(\kappa/(R A_i))^2\}.
\]
This defines all degree thresholds before the tree begins. Use \(\xi=\min_i\xi_i\), \(\eta=\xi^2/(2C)\), and lightness threshold \(\delta=\omega\xi^2/(16C^2K_J)\). Lemma~\ref{lem:strong} with the eligible light occurrences in \(U\) bounds the number of centers with any strong zero neighbor outside \(V_*\) by \(\omega n/8\), since there are at most \(K_J q\) such zeros.

For each nonempty omission \(R'\subseteq\{0,\ldots,J-1\}\), let \(i=\min R'\). Use \(R'\) as the index of the coefficient \(c_{R'}\) in \eqref{eq:bands}. The parameter \(R\) above is a cap multiplier. Partition the variables outside the omitted intervals into
\[
  U_i^{\rm var}=H\cup\bigcup_{l<i} I_l,\qquad
  V_{R'}=V_*\cup\bigcup_{l>i,\ l\notin R'} I_l .
\]
The first set contains at most \(K_i q\) zeros. In the second, the total number of occurrences is at most \(n\alpha_{i+1}q\). The gap between these bounds lets us set the accuracy on the first side before fixing the scan budget on the second.

Fix \(p\in H'\). In \(j\in T_p\) drop \(p\), every strong neighbor of \(p\) and the omitted intervals. For the resulting term let \(v_{pj}\) indicate absence of a zero in \(V_{R'}\). Give each remaining zero \(s\) in \(U_i^{\rm var}\) exponent \(L_s\) for a light occurrence in \(H'\), and exponent \(D+1\) otherwise. In particular the old high variables in \(H\setminus H'\) have the larger exponent. Denote the sum of these exponents by \(a_{pj}\). The ideal polynomial is
\[
 F_p(z)=q^{-1}\sum_{j\in T_p}v_{pj}z^{a_{pj}} .
\]
For \(k<D\) a term contributes to the cumulative statistic through \(k\) only when it passes the weight test in \(H\) and the zero test in \(V_*\), always after removing the strong neighbors and \(p\). Subject to these two conditions, the term contributes exactly when the set of intervals containing remaining zeros is contained in \(R'\). The strong neighbors are the same for all omissions. In particular, an omitted interval cannot change which neighbors are removed from a different interval. Equation~\eqref{eq:bands} therefore bounds the error from omission by \(C/B_*\) in units of \(q\).

Draw a fresh independent uniform label in \([0,1]\) for each variable in \(U_i^{\rm var}\), and scan variables of label at most \(\rho_i\). Independently sample terms of \(U\) with probability \(A_i/q\). For each grid node \(z\), use a zero of exponent \(l\) if its label is at most \(1-z^l\). This uses only scanned labels since \(L_s\le1+\lceil2\ln X\rceil\le D\). Define \(\widehat F_p(z)\) by counting sampled terms of \(T_p\) with \(v_{pj}=1\) and no used zero after the omissions, then dividing by \(A_i\).

\begin{lemma}\label{lem:variance}
For the ideal experiment before enforcing caps, the estimate is unbiased and
\[
 \Var(\widehat F_p(z))\le C/A_i+C\xi .
\]
\end{lemma}
\begin{proof}
Condition on the variable labels. The conditional mean is the sum of the corresponding indicators over \(j\in T_p\) divided by \(q\), and the variance is at most \(|T_p|(A_i/q)/A_i^2\le C/A_i\). The unconditional mean is \(F_p(z)\) by independence within each term.

For the remaining variance, put \(W_j=v_{pj}\ind[\text{no used zero after the omissions}]\). Resample one zero's label, say that of \(s\), writing \(W_j'\) for the new indicator. Fewer than \(\xi q\) summands can change, since strong neighbors have been dropped. Cauchy--Schwarz and the Efron--Stein inequality give
\[
 \Var\left(q^{-1}\sum_{j\in T_p} W_j\right)
 \le \frac{\xi}{2q}\sum_s\sum_{j\in T_p}\E[(W_j-W_j')^2].
\]
For fixed \(s,j\), the probability of a change is twice the probability of changing from zero to one by exchangeability. This latter event requires that \(s\) was the unique used zero of the term after omissions. For a fixed \(j\) these original events of uniqueness are disjoint over \(s\). The bound is therefore \(\xi |T_p|/q\le C\xi\).
\end{proof}

To implement the ideal test, scan the part of each sampled term in \(V_{R'}\) up to its first zero, without removing strong neighbors. Flag every center having a strong neighbor among these returned zeros or the sampled label zeros. For an unflagged center the observed test equals the ideal one. In particular, the center itself belongs to \(H\), disjoint from \(V_{R^\prime}\). The scan reports only the first zero. If this changes the test for a center, the scanned part contains a zero but every zero in it is strong for that center. In that case the first one already flags the center. On the label side the scanned addresses are known individually, so strong neighbors can be omitted directly. This argument permits one scan per sampled term. We analyze the ideal estimates before any flag conditioning.

\begin{proof}[Proof of Lemma~\ref{lem:scores}]
For each center and omission choose a compatible polynomial at its grid by a fixed tie rule, using zero if necessary, and estimate all cumulative counts. Take their signed sum, multiply by \(q\), and project onto \([0,Cq]\). Take the union of flags over all omissions. Set every score of a flagged center to \(Cq\). If all ideal grid estimates at an unflagged center are accurate, the deviation from the full statistic with strong neighbors dropped is at most
\[
                   (C/B_*+Lv_*)q\le\omega q/4 .
\]
Indeed the interpolation error is at most \(v_*\) for each normalized cumulative count, \(Lv_*=\omega/8\) and \(C/B_*\le\omega/8\). Projection cannot increase the distance to a count in \([0,Cq]\). The signed combination has now been compared to a single count with strong neighbors removed. Dropping strong zeros can only enlarge this count relative to the original statistic. Thus the inequality for a zero holds even when flagged. For a one with no strong zero neighbor the two statistics agree, and such a center is never flagged.

For each center and omission the probability of any inaccurate ideal grid value is at most \(N_i(C/A_i+C\xi)/\theta_i^2\le e_*\) by Lemma~\ref{lem:variance} and Chebyshev's inequality. Sum over omissions. The expected counts of inaccurate centers and inaccurate zeros are at most \(\omega^{16}n\) and \(\omega^{16}Kq\). Markov's inequality at \(\omega n/2\) and \(\omega q\) gives failure at most \((2+K)\omega^{15}\). The strong-neighbor bound accounts for at most another \(\omega n/8\) exceptional ones.

Cap the label scan at \(2\rho_i n\) bits and \(2\rho_i K_i q\) zeros. Stop at the first excess zero. Cap the term count and scanned-part length before reading their bits at \(RA_i q\) and \(RA_i\alpha_{i+1}qd\). An excess ends this path and discards its columns. Any rows on an aborted path have no remaining column partners there. In the ideal draw the latter two expectations are at most \(A_i q\) and \(A_i\alpha_{i+1}qd\), respectively. Thus the term caps fail with total probability at most \(2B_*/R\). Before capping, the number of selected labels is binomial with at most \(n\) trials. For a fixed retained column at most \(K_iq\) of these trials are on zero positions. Thus the label caps have binomial tails. We bound failures before conditioning on any cap or flag. Each term scan makes at most one mistake, so apart from rounding the charge in units of \(P\) is at most
\[
 4B_*\max_{i<J}\rho_i\sqrt{K_i}+2B_* R\max_{i<J} A_i\sqrt{\alpha_{i+1}}
 \le5\omega^{12}.
\]
The uniform size estimate in Section~\ref{sec:size} makes the total failure probability at most \(\omega^6\) and absorbs the rounding cost. Averaging the indicator of the union of these failures against the current column distribution fixes all samples at the start of the batch. The ideal inequalities then hold pointwise on surviving columns even if later observations change their relative masses. No term need be deleted by these observations.
\end{proof}

\section{Charging the search to the distribution on negative inputs}\label{sec:search}
We continue the induction for \eqref{eq:posteriorgoal}. Consider one block \(G\) and the fixed vectors of Section~\ref{sec:degree}. Each time we restart, recompute the scores and the current high set, leaving the original degree intervals unchanged. A zero found in a search deletes all terms containing it. A one preserves the family. In particular every positive row retains a witness. The aim is to make a zero unlikely at each high center that still belongs to many terms.

\subsection{When to inspect a center}
For any current family \(U'\), write \(a'_p=g_{U'}(p)/q\). We use a second kind of split. Let \(r,c\) denote the fractions of the two masses answering zero on bit \(p\). If \(a'_p>0\) and
\begin{equation}\label{eq:postsplit}
 c>D/(d(a'_p)^2),
\end{equation}
we may query \(p\) and delete the terms containing \(p\) on the zero branch. The total cost of all such splits is \(O(P/\sqrt D)\). Indeed, the potential \((q+|U'|/q)\sqrt{\mu\nu}\) is nonincreasing in sum under all ordinary splits, deletions and column losses. At this special split its drop divided by \(\sqrt{\mu\nu}\) is at least
\[
 \frac q2(\sqrt r-\sqrt c)^2+a'_p\sqrt{rc}
 \ \ge\ \frac{a'_p}{2}(r+c)
 \ \ge\ \frac{a'_p\sqrt c}{4}(\sqrt r+\sqrt c).
\]
The first bound uses \(1-\sqrt{rc}-\sqrt{(1-r)(1-c)}\ge(\sqrt r-\sqrt c)^2/2\), and the second uses \(a'_p\le q\). The absolute cross contribution is at most \(\sqrt{\mu\nu}(\sqrt r+\sqrt c)\). The initial potential is at most \(2q\), so \eqref{eq:postsplit} bounds the sum of these charges by \(8q\sqrt{d/D}=8P/\sqrt D\).

\paragraph{Degree changes within an epoch.}
Start with \(U=U_0\) and take a batch from Lemma~\ref{lem:scores} on the current family \(U\) at the start of every epoch. With the scores fixed, use \eqref{eq:postsplit} greedily on \(p\in H'\) with positive current degree, updating the posterior at each node. Stop and restart the epoch on the smaller family as soon as at least \(\omega^4q^2\) terms have been deleted in this epoch. This kind of restart occurs at most \(\omega^{-4}\) times on a path. A previously queried one never satisfies \eqref{eq:postsplit} again, and a queried zero in these splits has remaining degree zero.

When no such split is possible and fewer terms have been deleted, put
\[
 S=\{p\in H':a'_p<a_p/2\}.
\]
Then \(|S|\le2CX^2\omega^4 n\), by counting the incidences lost in the deleted terms of width at most \(Cd\). Consider the posterior expected number of terms of \(U\) containing a zero in \(S\). If it exceeds \(\omega q^2\), scan \(S\) up to a cap of \(Kq\) zeros, stopping at the first excess zero, delete terms through its zeros and restart. On the kept columns the scan never exceeds the cap. With the terms already deleted, the expected decrease over the entire epoch on this branch exceeds \(\omega q^2\). Otherwise the epoch terminates at this node.

For the accounting, complete this scan on every entering column even if its row mass becomes zero during the scan. The bound on zeros holds since \(S\subseteq H'\subseteq H\). Such a column needs no further epoch once its scan ends. This convention adds no cross charge since the extra nodes have zero row mass.

Each restart following a scan has \(S\ne\varnothing\), so at least one term was already deleted in that epoch. In the finite tree without a scan-count cap the sum of the column masses of nodes starting such a scan is at most \(1/\omega\). For a scan node \(t\) let \(D_t(y)\) count distinct terms present at the epoch start and deleted by the end of this scan on column \(y\). This includes the deletions before the scan. With \(\nu_t\) the arriving mass,
\[
 \omega q^2\sum_t\nu_t\le\sum_t\nu_t\E[D_t(y)\mid t]
 =\sum_y v_y^2\sum_{t\text{ visited by }y}D_t(y)\le q^2 .
\]
The last inequality holds since different epochs delete disjoint sets on each column path. A column later discarded still pays only for earlier deletions. Thus we may abort before exceeding \(\lceil16/\omega\rceil\) scans, discarding column mass at most \(1/16\). This can be done by truncating the uncapped tree, with no change to earlier posteriors. The sum of scan charges is
\[
 O\!\left(\omega^{-1}\sqrt{CX^2\omega^4 K}\,P\right)+o(P/X)=o(P/X).
\]
The number of batches is at most one plus the number of restarts. Thus there are at most \(2\omega^{-4}\) batches on a truncated path for large \(X\). Their total cost is \(o(P/X)\) and their total mass loss is at most \(2\omega^2\). In particular more than half the original column mass remains.

\subsection{Bounding the lower tail of the blocker weight}
At a terminal node with positive masses, take expectation in its negative posterior. The family \(U\), weights and scores still refer to the start of this epoch. For each \(p\in H'\) let \(c_p\) denote its posterior probability of being zero. The stopping rule and the original zero bound imply
\[
 c_p\le\frac{4D}{d a_p^2}<\frac12\quad(p\in H'\setminus S),\qquad
 \sum_{p\in H'} c_p\le Kq .
\]
Let \(x_h\) denote the expected number of eligible clean terms of weight exactly \(h\) in \(U\), divided by \(q^2\), and \(b_h=\sum_{k=0}^h x_k\). Then \(x_0=0\). For \(1\le h\le D\),
\begin{equation}\label{eq:weightedrec}
 h x_h \le X^{O(1)}\omega+
     8AD\sum_{l=1}^h l e^l b_{h-l}.
\end{equation}

To see this, omit terms with a zero in \(S\), at cost at most \(h\omega\). Each zero \(p\) of every other term counted by \(x_h\) contributes \(l=L_p\) through \(S_{p,h-l}\). Indeed removing a light zero leaves a clean term, and the cumulative count can only add contributions. Thus
\[
 h x_h\le h\omega+
 \frac{1}{q^2}\sum_{\substack{p\in H'\setminus S\\ L_p\le h}}
 L_p\E[\ind[y_p=0]S_{p,h-L_p}].
\]
For \(p\) in this sum the odds satisfy \(c_p/(1-c_p)\le 8D/(d a_p^2)\). Since the public score is fixed at the node,
\[
 \E[\ind[y_p=0]\widehat S_{p,k}]
 =\frac{c_p}{1-c_p}\E[\ind[y_p=1]\widehat S_{p,k}].
\]
Use the score bounds on the two sides with \(k=h-L_p\) for \(L_p\le h\). After summing with weights \(L_p\) and dividing by \(q^2\), the total error is at most
\[
 \frac{D}{q^2}\left(
 \omega q\cdot Kq+Cq\cdot\omega q+
 \frac{8DX^4}{d}\bigl(\omega q n+Cq\cdot\omega n\bigr)\right)
 = X^{O(1)}\omega .
\]
For \(y_p=1\), a term counted by \(S_{p,h-l}\) is clean of weight at most \(h-l\). Its contribution summed over centers of weight \(l\) is at most
\[
 \sum_{\substack{p\in j\cap H'\\L_p=l}}
 \frac{8Dl}{d a_p^2}\le 8Dl e^l w_j\le 8ADl e^l .
\]
All counts use \(U\) even for terms deleted within this last epoch, so both score comparisons refer to exactly the same family. This proves \eqref{eq:weightedrec}.

For \(F(z)=\sum_{h=0}^D x_h z^h\) and \(0\le z\le1/(2e)\), use \(\sum_{h=0}^D b_h z^h\le F(z)/(1-z)\) in \eqref{eq:weightedrec} to obtain
\[
 F'(z)\le X^{O(1)}\omega+
 \frac{8AD e}{(1-ez)^2(1-z)}F(z)
 \le X^{O(1)}\omega+128AD F(z).
\]
Since \(F(0)=0\), integration gives \(b_D\le(2e)^D F(1/(2e))\le X^{O(1)}\omega e^{130AD}=o(\beta)\). Thus a single accuracy scale suffices for the whole distribution.

\subsection{Bounding the terminal blocks}
First set aside the rows with a surviving ineligible witness. At this node the corresponding submatrix is feasible for the disjunction of at most \(m/A\) terms. The induction hypothesis with \(q'\le q/\sqrt A\) and \(n/q'\ge d\) bounds its contribution by
\[
 A^{-1/8}M P\bigl(X^{-1}+(Q/q)^{1/4}\bigr)\sqrt{\mu\nu}.
\]
If there are no such rows the cost is zero. Assign each remaining row a surviving eligible witness. All subsequent charges at this node are in units of \(\sqrt{\mu\nu}\), using the normalized restrictions of \(u,v\).

Keep \(H'\), \(L_p\), \(c_{ps}\), eligibility and heavy occurrences fixed from the epoch start, even when other terms have since been deleted. Use only surviving terms as witnesses. Independently sample each variable \(s\) as a pivot with probability \(c/d\), for a parameter \(c\) chosen below. If more than \(2cq\) pivots occur, use empty lists before building the cells. This has probability \(o(1)\). Give each pivot a distinct cell index even if contents coincide. The cell of \(s\) consists of \(p\in H'\) with \(c_{ps}\ge\eta q\). Each cell has size at most \(C^2d/\eta\) since \(\sum_p c_{ps}\le C^2qd\). The initial list for term \(j\) consists of the cells of its pivots \(s\in j\). If it has more than \(w\) entries, discard its entire list.

Analyze the uncapped pivot draw. Fix a surviving term with a heavy high zero \(p\), choosing one such zero before sampling pivots. The chance of missing all pivots in the term whose cells contain \(p\) is at most \(e^{-c\delta}\). The expected number of lost terms due to lists longer than \(w\) is at most \(cCq^2/w\). The expected total number of high zero incidences in the sampled cells is at most \(c C^2Kq/\eta\), by the same codegree sum with \(p\) fixed. A cell with more than \(B\) zeros can occur on at most \(Cq\) lists. The expected number of terms affected by overflow is therefore at most \(cC^3Kq^2/(\eta B)\). 
Use
\[
 c=\delta^{-1}\ln(512/\beta),\quad
 w=\lceil512cC/\beta\rceil,\qquad B=\lceil512cC^3K/(\eta\beta)\rceil .
\]
The sum of the three expected losses is at most \(3\beta q^2/512\) on each column. On an excessive pivot draw use an empty cell family and charge all terms as losses. Its probability is \(o(\beta)\) by the uniform size condition. Taking the posterior average of the loss first and then minimizing over draws gives one public choice at the node with posterior expected loss at most \(\beta q^2/128\), including the excessive draws. Use the common cell prefix and completion as in Lemma~\ref{lem:leaf}. Write \(S_0\) for the prefix set, distinct from the set \(S\) of centers whose degree has dropped. Fix \(S_0\) and a witness group \(j\). Work throughout with \(G_j\circ E_{S_0\cup H_j}\), where \(G_j\) is the terminal restriction of \(G\) to this group. Within the group, passing the tests and the cases below select whole columns. The equality mask remains in place even when we pass to a bit mask, since the two entrywise products commute. Thus feasibility bounds each restricted bit matrix. We combine groups only after estimating their separate actions on the column vector.

Take \(L_j=j\setminus H'\) in Lemma~\ref{lem:leaf}. A zero outside \(H'\) costs in aggregate at most \(P/X\) by the first-zero partition, since these variables have total length in \(U\) at most \(n\alpha_0q\).

The posterior expected number of remaining passing terms with a heavy zero, a zero in \(S\), or clean weight at most \(D\), is at most \(O(\beta q^2)+(\omega+b_D)q^2\) among eligible survivors. The first-zero partition on those terms costs \(O(\sqrt{C\beta}P)\) in the bilinear form. Indeed the squared column-vector norm on each witness group's passing subset is exactly its posterior probability, so the last estimate of Lemma~\ref{lem:leaf} uses only their sum.

Every other passing pair has total weight greater than \(D\) with all its zeros in \(H'\setminus S\). If the number of zeros is at least \(D/2\), split the entry uniformly among their masks. Write \(a_j\) for the restriction of the normalized row vector to group \(j\). For bit \(p\) the column multiplier is zero unless \(y_p=0\) and otherwise at most \(2/D\). The resulting column vector has norm at most \(2\sqrt{c_p}/D\). Using feasibility separately for each bit in the witness, this part costs at most
\[
 \frac2D\sum_j\|a_j\|\sum_{p\in C_j^*}\sqrt{c_p}
 \le \frac4{\sqrt{Dd}}\sum_j\|a_j\|\sum_{p\in j\cap H'}\frac1{a_p}
 \le 4A P/\sqrt D ,
 \qquad C_j^*=j\cap(H'\setminus S).
\]
Here \(\sum_j\|a_j\|\le q\). Otherwise the sum of \(L_p-1\) over the zeros exceeds \(D/2\). Split in proportion to these excesses. For fixed \(j\), put \(e_j(y)=\sum_{p\in j:y_p=0}(L_p-1)\) on these columns. Let \(b_{jp}(y)=b(y)/e_j(y)\) on this case with \(y_p=0\) and \(L_p>1\), and zero elsewhere, where \(b\) denotes the normalized column vector. The number of positive excesses is at most \(e_j(y)\), so \(\sum_p\|b_{jp}\|^2\le2/D\). The equality mask for this group remains on each bit matrix. The cost for the group is at most \(\|a_j\|\sum_{p\in j\cap H'}(L_p-1)\|b_{jp}\|\). Thus Cauchy--Schwarz first over bits and then over witnesses bounds the cost by
\[
 \left(\frac2D\sum_{p\in H'}g_U(p)(L_p-1)^2\right)^{1/2}
 =O(P/\sqrt D).
\]
The last estimate follows from \(g_U(p)=qa_p\), \(|H^\prime|\le n\), \(nq=P^2\) and boundedness of \(a\lceil\max\{0,\ln(1/a)\}\rceil^2\) for \(a>0\). Both mask calculations are made after fixing the group and prefix.

Terminal nodes have disjoint row sets and disjoint column sets, so Cauchy--Schwarz gives \(\sum\sqrt{\mu\nu}\le1\). For the initial block \(G\) the projected pairing satisfies \(u^\top G\Pi_{Y'}v=\|G\|\|\Pi_{Y'}v\|^2\). Passing back to the norm costs a factor at most two. Indeed the exclusion costs are at most \(1/32+1/16+2\omega^2<1/2\). Use the posterior before any later truncation to bound each cross contribution, with the corresponding coordinates of the test vector set to zero for the discarded columns. No change of singular vectors along the tree is required. Since \(P'/P=(q'/q)^{1/2}\) for the smaller family on the same \(n\) bits, the larger of the two ratios for the terms in \eqref{eq:posteriorgoal} is \((q'/q)^{1/4}\le A^{-1/8}\). Since \(2A^{-1/8}=1/4<1\), the recursive contribution is absorbed in \eqref{eq:posteriorgoal} for sufficiently large \(M\), once the remaining \(O(P/X)\) charges are verified.

\subsection{Choosing the input threshold}\label{sec:size}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}(i)]
Write \(E_0(z)=z\), \(E_{l+1}(z)=\exp(E_l(z))\). Set
\[
 Z_i=\exp(J+D+X)+1/\alpha_i,\qquad T=E_{2J+2}(Z_0),\qquad Q=E_2(T).
\]
The reciprocals of \(\omega,\kappa,v_*,e_*\) and the number of epochs on a truncated path are bounded by fixed powers of \(Z_0\). In one recursion step \(K_i,1/\rho_i,N_i\) are polynomially bounded in \(Z_i\), and \(1/\theta_i\le\exp(Z_i^{O(1)})\) by \eqref{eq:rategrid}. Consequently \(Z_{i+1}\le E_2(Z_i)\) for large \(X\). This leaves two extra exponentials in \(T\) for the final parameters, including cell sizes in units of \(d\), the number of cells in units of \(q\), the list length and the answer cap. They and their positive reciprocals are all bounded by \(T\).

For \(q,d\ge Q\) all sampling probabilities are valid. The rounding corrections to the charges, divided by \(P\), are at most \(T^{O(1)}/\sqrt s\) by subadditivity of the square root. The label count and label zero count are dominated by binomials with the stated trial counts and rates, rounding trial counts up if necessary. The probability of a pivot excess has the same type of bound. The total binomial tail is at most \(T^{O(1)}e^{-\Omega(s/T^2)}\). Finally taking the prefix size in Lemma~\ref{lem:leaf} bounds \eqref{eq:cell}, divided by \(P\), by
\[
 T^{O(T)}\bigl(q^{-1/(2T)}+q^{-1/4}\bigr)=o(1/X).
\]
Indeed \(r\ge q^{1-1/(2w)}\) whenever the completion is needed, and the number of cells is at most \(Tq\). These estimates are uniform and the binomial and rounding errors are smaller than any fixed power of \(\omega\). This verifies the size requirements of the induction.

Recall \(s=\min\{q,d\}\) and put \(Y=\log^*s\). It suffices to have \(s\ge QX^4\), since then \((Q/q)^{1/4}\le X^{-1}\). Since \(J=O(X^2)\), \(\log^*(QX^4)=O(X^2)\). Fix \(c_1\) with \(\log^*(QX^4)\le c_1 X^2\) for large \(X\). Take \(X=c_0\sqrt Y\) with \(0<c_1c_0^2<1\). Then \(\log^*(QX^4)<Y\), so \(QX^4<s\) by monotonicity. Equation~\eqref{eq:posteriorgoal} gives \(O(P/\sqrt Y)\). 
For arbitrary signs use the monotone lift of Section~\ref{sec:matrix}. Doubling \(n\) increases \(P\) by \(\sqrt2\) and cannot decrease \(s\). Equation~\eqref{eq:adv} finishes the proof.
\end{proof}

\section{Hard formulas from overlapping linear tests}\label{sec:source}
We turn to the lower bounds in Theorems~\ref{thm:main} and~\ref{thm:formula}. The upper proof used a variable that blocks many terms as an opportunity to simplify the formula. For a lower bound we must design overlapping tests whose combined sensitivity to every one-bit query stays small. We first give the matrix construction, then build the coefficients and supports. The final choice of parameters depends on the term budget.

\subsection{A common adversary in the Walsh basis}
Here \(N\) denotes the number of bits before lifting signs, and \(M\) counts tests before expansion into DNF terms.
Write \([N]=\{1,\ldots,N\}\) and \(z_+=\max\{z,0\}\). Fix \(M\) public supports \(S_j\subseteq[N]\) and full-row-rank binary matrices \(H_j\) with \(h\) rows and \(|S_j|\) columns. The supports need not be distinct. Coordinates of \(x_{S_j}\) are listed in a fixed public order. Consider
\begin{equation}\label{eq:union}
 K_j=\{x\in\F^N:H_jx_{S_j}=0\},\qquad
 f(x)=\ind\left[x\in\bigcup_{j=1}^M K_j\right].
\end{equation}
Each test accepts a \(2^{-h}\) fraction of the cube. We assume \(M2^{-h}\le1/2\). The matrix below uses the repeated labels allowed in Section~\ref{sec:matrix}.

\begin{lemma}\label{lem:shared}
Suppose \(T\ge1\) and \(r\ge0\) are integers and
\(\wt(H_j^\top z)>2(r+1)\) for each \(j\) and each \(0\ne z\in\F^h\), where \(\wt\) denotes Hamming weight. Let \(\mu\) denote a distribution on the tests. Suppose \(p_j(A)\in[0,1]\) are defined for \(|A|\le T\), with \(p_j(\varnothing)=1\) and \(p_j(A)=0\) when \(|A\cap S_j|>r\). If for every \(|A|<T\) and \(i\notin A\),
\begin{equation}\label{eq:energy}
 \sum_j\mu_j\bigl(p_j(A)-p_j(A\cup\{i\})\bigr)^2\le B,
\end{equation}
then \(Q_2(f)=\Omega(T/(1+T\sqrt B))\), with an absolute implied constant.
\end{lemma}

\begin{proof}
For \(a\in\F^N\) let \(\chi_a(x)=2^{-N/2}(-1)^{a\cdot x}\) denote a normalized Walsh character. Identify frequencies with their supports \(A\). Put \(c_j(a)=(T-|A|)_+p_j(A)\), taking zero outside the domain of \(p_j\). Let \(R_j\) restrict rows to \(K_j\). Give the following blocks common columns indexed by the full cube and stack them vertically,
\[
 G_j=\sqrt{\mu_j}\,2^{h/2}R_j\sum_{a\in\F^N}c_j(a)\chi_a\chi_a^\top.
\]
Keep only negative columns of the stack to form \(\Gamma\). Row \((j,x)\) has positive label \(x\).

For a fixed \(j\), the vectors \(2^{h/2}R_j\chi_a\) with \(|A\cap S_j|\le r+1\) are orthonormal. They have unit norm since \(K_j\) has codimension \(h\). The difference of two distinct such frequencies has weight at most \(2(r+1)\) on \(S_j\). Every nonzero element of \(K_j^\perp\) vanishes off \(S_j\) and restricts to some \(H_j^\top z\ne0\) on \(S_j\). Hence the difference lies outside \(K_j^\perp\), and its character sums to zero on \(K_j\).

Multiply the full stack from the left by the unit vector consisting of \(\sqrt{\mu_j}\) times the unit constant vector in each block. Only the constant character survives, giving \(T\chi_0^\top\). At least half of the inputs are negative by the union bound, so \(\norm{\Gamma}\ge T/\sqrt2\).

Let \(Z_i\) multiply each basis vector by \((-1)^{x_i}\) on the appropriate index set. Since \(G_j\circ\Delta_i=(G_j-Z_iG_jZ_i)/2\) and \(Z_i\chi_a=\chi_{a+e_i}\), the masked block before column deletion sends \(\chi_a\) to
\[
 \frac{\sqrt{\mu_j}}2\bigl(c_j(a)-c_j(a+e_i)\bigr)\,2^{h/2}R_j\chi_a.
\]
A nonzero coefficient implies \(|A\cap S_j|\le r+1\), which explains the extra unit in the weight condition. Distinct Walsh basis vectors have orthogonal images in the stack. Deleting columns cannot increase the norm, whence
\[
 \norm{\Gamma\circ\Delta_i}
 \le \tfrac12\max_a\left(\sum_j\mu_j
     (c_j(a)-c_j(a+e_i))^2\right)^{1/2}
 \le \tfrac12(1+T\sqrt B).
\]
For the last step, order the two supports by inclusion. If the smaller has size at least \(T\), both coefficients vanish. Otherwise the scalar factor changes by one and the remaining change has weighted Euclidean norm at most \(T\sqrt B\) by \eqref{eq:energy}. Applying \eqref{eq:adv} proves the claim.
\end{proof}

For a fixed excess over the quadratic size exponent we will have \(T=\Theta_\varepsilon(N)\). In Lemma~\ref{lem:quant} the ratio \(T/N\) tends to zero. Both applications use the absolute constant in Lemma~\ref{lem:shared}.

For Theorem~\ref{thm:formula}(i) we use \(M=\lceil N^2/k^2\rceil\) linear tests, each on \(k=\Theta_\varepsilon(\log N)\) bits. The adversary matrix assigns a coefficient to each test at every Walsh frequency. The coefficient must vanish when too many bits of the test appear in the frequency. A separate hard cutoff for each test may change many coefficients when a single bit is added. For instance, several tests can share that bit and all have exactly the cutoff number of other bits present. We enlarge the frequency support before applying a cutoff, charging a fixed price for every added bit. The gain from making one bit free is bounded by its price. Integrating over the cutoff turns this bound into a bound on the total change of all coefficients.

\subsection{A cutoff from supermodular maximization}

For \(0<a<b\) define
\[
 \mathcal H_t(U)=\sum_{j=1}^M (|U\cap S_j|-t)_+,\qquad a\le t\le b.
\]
Assume that for some integer \(T\ge1\) and \(C>0\),
\begin{equation}\label{eq:expansion}
 \mathcal H_a(U)\le C|U|\qquad (|U|\le4T).
\end{equation}

\begin{lemma}\label{lem:closure}
There exist numbers \(p_j(A)\in[0,1]\), for \(|A|\le T\), with
\[
 \begin{aligned}
 p_j(\varnothing)&=1,\\
 p_j(A)&=0 &&\text{if } |A\cap S_j|>b,\\
 \sum_{j=1}^M |p_j(A)-p_j(A\cup\{i\})|&\le\frac{2C}{b-a}
       &&\text{if } |A|<T,\ i\notin A .
 \end{aligned}
\]
\end{lemma}

\begin{proof}
Put \(q=2C\). For each \(t\in[a,b]\), maximize
\[
 F_t(A)=\max_{\substack{U\supseteq A\\ |U|\le4T}}
                \bigl(\mathcal H_t(U)-q|U\setminus A|\bigr).
\]
Since \(U=A\) gives nonnegative value, every maximizer satisfies
\[
 0\le C|U|-q(|U|-|A|),\qquad |U|\le2|A|.
\]
In particular, the union of any two maximizers for sets of size at most \(T\) fits within the cap \(4T\).

The function \(L_t(U)=\mathcal H_t(U)-q|U|\) is supermodular. Indeed, the gain in \((|U\cap S_j|-t)_+\) from adding an element of \(S_j\) is nondecreasing in the current intersection size. For \(A\subseteq B\) of size at most \(T\), let \(U,V\) maximize the objectives for \(A,B\), respectively. Then \(U\cap V\) is feasible for \(A\), and \(U\cup V\) is feasible for \(B\) by the size bound. Supermodularity gives
\[
 L_t(U)+L_t(V)\le L_t(U\cap V)+L_t(U\cup V).
\]
The reverse inequality follows from optimality, since the two objectives differ from \(L_t\) only by constants. Both new sets are maximizers. Taking \(A=B\) and repeatedly forming unions gives a unique largest maximizer \(U_t(A)\). Applying the same argument to the largest maximizers for \(A\subseteq B\) gives \(U_t(A)\subseteq U_t(B)\).

Define
\[
 J_t(A)=\{j:|S_j\cap U_t(A)|>t\}.
\]
For \(B=A\cup\{i\}\), \(i\notin A\), \(|A|<T\), we have \(J_t(A)\subseteq J_t(B)\) and
\[
 0\le F_t(B)-F_t(A)\le q.
\]
For the lower bound use \(U_t(A)\cup\{i\}\) for \(B\), which is feasible by the size bound. Adding \(i\) cannot decrease \(\mathcal H_t\), and the price paid for other bits does not increase. For the upper bound use \(U_t(B)\) for \(A\), paying an extra \(q\).

For fixed \(A\), \(F_t(A)\) is a continuous piecewise linear function of \(t\), the maximum of finitely many such functions. Partition the interval at the kinks of every candidate objective and the crossings of distinct affine pieces. On each open piece the set of optimizers is constant, so the largest optimizer and its active set are measurable. Outside finitely many breakpoints the derivative of \(F_t(A)\) is \(-|J_t(A)|\), since it agrees locally with the objective of an optimizer and tied objectives on an interval have equal slope. Consequently
\[
 \begin{aligned}
 \int_a^b |J_t(B)\setminus J_t(A)|\,dt
 &=F_a(B)-F_a(A)-F_b(B)+F_b(A)\\
 &\le q .
 \end{aligned}
\]
Set
\[
 p_j(A)=1-\frac1{b-a}\int_a^b\mathbf1[j\in J_t(A)]\,dt.
\]
Nesting of the sets \(J_t\) proves the last inequality of the lemma. At the empty set, the size bound forces the maximizer to be empty. If \(|A\cap S_j|>b\), every feasible enlargement puts \(j\) in \(J_t(A)\) throughout the interval. This proves the other two assertions.
\end{proof}

\subsection{A fixed excess above the quadratic exponent}\label{sec:lower}

Write \(d=\lceil\log_2 N\rceil\), \(h=3d\), \(u=\lfloor\varepsilon\log_2 N\rfloor-1\), \(k=h+u\), and \(M=\lceil N^2/k^2\rceil\). We work with \(N\) large enough that \(u>0\) and \(k\le N\). Let
\[
 H_2(x)=-x\log_2 x-(1-x)\log_2(1-x)
\]
denote binary entropy. Choose a constant \(0<\rho<1/2\) with \(H_2(\rho)<\varepsilon/(2(3+\varepsilon))\), and put
\[
 \beta=\rho/8,\qquad \delta=2^{-3/\beta},\qquad
 T=\lfloor\delta N/4\rfloor,\qquad a=\beta k,\qquad b=2\beta k .
\]
The two uses of small constants are distinct. The code must separate frequencies up to local weight \(b+1\). The support family must satisfy \eqref{eq:expansion} at the smaller threshold \(a\).
 
\begin{lemma}\label{lem:supp}
For any \(1\le k\le N\), \(M\le2^k\), \(0<\beta\le1/16\), \(\delta=2^{-3/\beta}\), \(a=\beta k\), and integer \(1\le T\le\delta N/4\), independent uniform \(k\)-subsets \(S_1,\ldots,S_M\) of \([N]\) satisfy \eqref{eq:expansion} with \(C=2\) with probability tending to one.
\end{lemma}

\begin{proof}
Fix \(U\) of size \(v\) with \(1\le v\le4T\), let \(p=v/N\), and put \(X_j=|S_j\cap U|\). The chance that any specified \(\ell\) positions in a sample without replacement all lie in \(U\) is at most \(p^\ell\). Hence
\[
 \mathbb E\left[p^{-(X_j-a)_+}\right]
 \le 1+\sum_{\ell>a}^k p^{a-\ell}\binom k\ell p^\ell
 \le 1+2^k p^a.
\]
Since \(p\le\delta\) and \(M\le 2^k\), independence gives
\[
 \mathbb E\left[p^{-\mathcal H_a(U)}\right]\le\exp(M2^k p^a)
 \le\exp(2^{-k})\le e.
\]
Markov's inequality bounds the chance of \(\mathcal H_a(U)>2v\) by \(e p^{2v}\). The union bound over all nonempty \(U\) of size at most \(4T\) gives at most
\[
 e\sum_{v=1}^{4T}(ev/N)^v=o(1).
\]
For \(v\le\sqrt N\) the terms are bounded by \((e/\sqrt N)^v\), and for larger \(v\) they are bounded by \((e\delta)^v\) with \(e\delta\le e2^{-48}<1\), uniformly even for varying \(\beta\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formula}(i)]
Since \(M\le N^2\le 2^k\), \(0<\beta<1/16\) and \(1\le T\le\delta N/4\) for large \(N\), Lemma~\ref{lem:supp} supplies a family satisfying~\eqref{eq:expansion} with \(C=2\). Fix such a family. Choose a binary matrix \(D\) of size \(h\times k\) for which
\begin{equation}\label{eq:code}
 |D^\top z|>\rho k\qquad(0\ne z\in\mathbb F_2^h),
\end{equation}
where vertical bars on binary vectors denote Hamming weight. For independent uniform entries and fixed nonzero \(z\), \(D^\top z\) is uniform on \(\mathbb F_2^k\). The probability of any failure is at most
\[
 2^{h-k}\sum_{\ell\le\rho k}\binom k\ell
 \le 2^{-u+kH_2(\rho)}=o(1).
\]
The binomial sum bound follows by weighting each term by \(\rho^\ell(1-\rho)^{k-\ell}\), which is at least \(2^{-kH_2(\rho)}\) in the indicated range. The bound tends to zero since \(u/k\to\varepsilon/(3+\varepsilon)\). In particular, \(D\) has full row rank.

Given \(h,k,\lfloor\rho k\rfloor\), one can also choose \(D\) deterministically in time polynomial in \(N\). Fix one column at a time so that the conditional expected number of nonzero \(z\) violating \eqref{eq:code} never increases. For each proposed column and each \(z\), the remaining weight is binomial with success probability \(1/2\), so the expectation can be computed exactly by summing binomial probabilities. There are \(2^h=O(N^3)\) choices of column and fewer than \(2^h\) nonzero vectors to check. The initial expectation is below one, so the final number of violations is zero.

Use \(H_j=D\) in \eqref{eq:union} with the coordinates of each support in increasing order.
Each test has \(2^{k-h}=2^u\) accepting patterns. Use one conjunction of \(k\) signed literals per pattern. For \(k\le N\), \(M\le 2N^2/k^2\). The number of literal occurrences is at most
\[
 Mk2^u\le(N^2/k+k)N^\varepsilon/2\le N^{2+\varepsilon}/k.
\]
Zero passes all tests. The positive fraction of the cube is at most \(M2^{-h}\le1/N\). Any positive certificate fixing \(c\) bits defines a positive subcube of measure \(2^{-c}\), so \(\log_2 N\le C_1(f)\le k\).

Set \(r=\lfloor b\rfloor\). Since \(2(r+1)\le4\beta k+2<\rho k\) for large \(N\), the weight requirement of Lemma~\ref{lem:shared} holds. For \(A'=A\cup\{i\}\) with \(|A|<T\), Lemmas~\ref{lem:closure} and~\ref{lem:supp} give
\[
 \left(\frac1M\sum_j (p_j(A)-p_j(A'))^2\right)^{1/2}
 \le\frac1{\sqrt M}\sum_j |p_j(A)-p_j(A')|
 \le\frac4{\beta k\sqrt M}\le\frac4{\beta N}.
\]
Under the uniform distribution on tests we may therefore take \(B=16/(\beta N)^2\) in~\eqref{eq:energy}. Taking \(T=\lfloor\delta N/4\rfloor\) in Lemma~\ref{lem:shared} gives \(\Omega_\varepsilon(N)\) queries.

To obtain exactly the input length in Theorem~\ref{thm:formula}(i), now let \(N\) denote the desired length after lifting signs. Start with \(n=\lfloor N/2\rfloor\) variables in the preceding construction. Replace the two signs of \(x_i\) by separate variables \(y_{i,1},y_{i,0}\) as in~\cite[Lemma~3]{CKK}. The resulting monotone DNF has the same number of literals and may ignore one final variable. Setting \(y_{i,1}=x_i\) and \(y_{i,0}=1-x_i\) recovers the original function with one query per simulated query. The ignored bit can be set to a copy of \(x_1\). Each term has \(k\) distinct variables. Setting every unspecified bit to zero shows that a positive certificate must fix all variables of some term to one. Thus \(C_1=k\) and \(Q_2=\Theta_\varepsilon(N)\).
\end{proof}

For fixed \(\varepsilon\), the number of tests is optimal up to a constant factor among disjunctions of arbitrary tests on at most \(k\) bits. Quantum search~\cite{bbht} over the tests uses \(O(k\sqrt M)\) queries since each test can be evaluated exactly by reading its support.

\section{From an occurrence budget to a term budget}\label{sec:circuit}
To prove Theorem~\ref{thm:main}(ii) we need quantitative control as the excess exponent tends to zero. Simply substituting a vanishing \(\varepsilon\) into Theorem~\ref{thm:formula}(i) would lose control of the query constant. We instead choose the number of tests and the frequency cutoff together. Recall \(L(x)=\sqrt{\log x\log\log x}\) with binary logarithms.
As in Section~\ref{sec:lower}, \(M\) denotes the number of tests. We now choose \(M\) to meet a prescribed budget \(m\) for the expanded formula. The construction will meet the budget even when every literal occurrence is charged. Later we charge only terms when substituting a conjunction for each variable.

\begin{lemma}\label{lem:quant}
For all sufficiently large \(m\), there exists a monotone DNF on \(s_m=2\lfloor\sqrt m/2\rfloor\) bits of width \(O(\log m)\) with at most \(m\) literal occurrences and query complexity at least
\[
             \sqrt m\,2^{-(1/2+o(1))L(m)}.
\]
\end{lemma}
\begin{proof}
Put \(Y=\log m\), \(L_m=L(m)\) and
\[
 \begin{aligned}
 N&=\lfloor\sqrt m/2\rfloor,& t&=\log N,& z&=\log t,& \eta&=z^{-1/3},\\
 a&=\lfloor\sqrt{2t/z}\rfloor,& b&=a+1,& \ell_0&=b+1,& C&=4z,\\
 h&=\lceil 2t\rceil+1,& u&=\lceil(1+\eta)\sqrt{2tz}\rceil,& k&=h+u,\\
 \gamma&=(1+2\eta)t/a,&\delta&=2^{-\gamma},&
 T&=\lfloor N\delta/4\rfloor,& M&=\lfloor N^2\delta^2 z^2\rfloor.
 \end{aligned}
\]
For sufficiently large \(m\), all integer counts are positive, \(k\le N\), \(2\ell_0<k\), \(\gamma=(1+o(1))\sqrt{tz/2}=o(t)\), \(M\le N^2\), and \(M2^{-h}\le1/2\). The factor \(z^2\) in \(M\) balances the closure price \(C\). Indeed the bound on \(T\sqrt B\) in Lemma~\ref{lem:shared} will be of order \(TC/\sqrt M\). Choosing \(M\) of order \(T^2 C^2\) leaves room for the \(2^u\) patterns of each test.

\paragraph{Local distance.}

Write \(V(k,d)=\sum_{\ell=0}^{\min(d,k)}\binom k\ell\) for integer \(d\ge0\). For a uniform independent-entry binary \(h\)-by-\(k\) matrix \(D\) and a fixed nonzero \(x\) of length \(h\), \(D^\top x\) is uniform. Thus the failure probability for distance strictly greater than \(2\ell_0\) is at most
\[
             (2^h-1)2^{-k}V(k,2\ell_0)\le 2^{-u}V(k,2\ell_0).
\]
For \(1\le d\le k\), inserting weights \((d/k)^\ell\ge(d/k)^d\) gives \(V(k,d)\le(k/d)^d(1+d/k)^k\le(ek/d)^d\). Hence
\[
 \begin{aligned}
 \log V(k,2\ell_0)
 &\le 2\ell_0\log(ek/(2\ell_0))\\
 &\le 2\big(\sqrt{2t/z}+2\big)
          \big(\tfrac12 z+\tfrac12\log z+O(1)\big)
 \le (1+o(\eta))\sqrt{2tz}.
 \end{aligned}
\]
The estimate uses \(k=2t+O(\sqrt{tz})\) and \(\ell_0\ge\sqrt{2t/z}\). The relative correction to \(\sqrt{2tz}\) in the upper estimate is \(O((\log z)/z+\sqrt{z/t})=o(\eta)\), including rounding in \(\ell_0\). The failure probability tends to zero since \(\eta\sqrt{tz}\to\infty\). Full row rank follows from the distance requirement. One successful matrix can serve every test.

\paragraph{Controlling intersections of supports.}

Choose \(M\) independent uniform \(k\)-subsets of \([N]\). Fix a nonempty \(U\) of size \(v\le4T\), put \(p=v/N\le\delta\), write \(X=|U\cap S|\) for a single support, and set \(\theta=1/z\). For \(\ell\) specified sample positions the chance that all land in \(U\) is at most \(p^\ell\), by sampling without replacement. Since \(a\) is integral,
\[
 \begin{aligned}
 \mathbb E[p^{-\theta(X-a)_+}]
 &\le1+\sum_{\ell=a+1}^k\binom k\ell p^{\ell-\theta(\ell-a)}\\
 &\le1+(kp)^a\sum_{j\ge1}(kp^{1-\theta})^j
 \le1+(kp)^a .
 \end{aligned}
\]
The last inequality uses \(k\delta^{1-\theta}=o(1)\). For \(\mathcal H_a(U)=\sum_{j=1}^M(|U\cap S_j|-a)_+\), independence gives
\[
 \mathbb E[p^{-\theta \mathcal H_a(U)}]\le\exp(M(kp)^a).
\]
To use a union bound over all \(\binom Nv\) choices, it suffices to bound this exponent by \(v\). Indeed
\[
 \log\big(M(kp)^a/v\big)
 \le t+a\log k-(a-1)\gamma
 =-2\eta t+a\log k+\gamma
 =-2\eta t+O(\sqrt{tz})\to-\infty.
\]
Here \(M\le N^2\) suffices. Since \(4z\theta=4\), Markov's inequality and the union bound give
\[
 \Pr[\exists\,U,\ |U|\le4T,\ \mathcal H_a(U)>4z|U|]
 \le\sum_{v=1}^{4T}\binom Nv e^v(v/N)^{4v}
 \le\sum_{v\ge1}(e^2\delta^3)^v=o(1).
\]
The empty set satisfies the inequality deterministically. Thus a single support family satisfies~\eqref{eq:expansion} for all required sets.

\paragraph{Applying the adversary and checking the budgets.}

Use Lemma~\ref{lem:closure} at \(a,b,C,T\) and the uniform distribution on the \(M\) tests. For \(r=\lfloor b\rfloor=b\), the distance above is exactly the strict condition \(>2(r+1)\). For the changes in Lemma~\ref{lem:closure}, the sum of squares is bounded by the square of the sum of absolute values. Since \(N\delta=2^{t-\gamma}\to\infty\), the floors give \(T\sim N\delta/4\) and \(\sqrt M\sim N\delta z\). Hence in~\eqref{eq:energy} we may take
\[
      \sqrt B=\frac{2C}{(b-a)\sqrt M},\qquad T\sqrt B=\frac{8zT}{\sqrt M}=2+o(1).
\]
Lemma~\ref{lem:shared} gives \(\Omega(N\delta)\) queries with an absolute implied constant. There are \(2^u\) patterns per test and \(k\) literals per pattern. By \(a\le\sqrt{2t/z}\),
\[
 2\gamma\ge(1+2\eta)\sqrt{2tz},\qquad
 \log(M k 2^u/N^2)
 \le -2\gamma+2\log z+\log k+u
 \le-\eta\sqrt{2tz}+O(z)\to-\infty.
\]
This verifies the occurrence budget since \(N^2\le m\). Doubling variables to separate opposite signs preserves the count and gives a monotone function on \(2N\le\sqrt m\) bits. One original query simulates one lifted query on complementary pairs, hence the monotone function inherits the lower bound.

Since \(t=Y/2+O(1)\) and \(z=\log Y+O(1)\), we have \(\gamma=(1/2+o(1))L_m\). Also \(N=\Theta(\sqrt m)\) and \(k=O(\log m)\), so the absolute constant in the query bound is absorbed in the \(o(1)\) term.
\end{proof}

\subsection{A prescribed number of terms}
For total Boolean functions with disjoint copies of the inner input, Reichardt~\cite[Theorem~1.5]{Reichardt} gives
\(Q_2(f\circ g)=\Theta(Q_2(f)Q_2(g))\).
We use the monotone version of Lemma~\ref{lem:quant} so that substitution adds no terms.

\begin{proof}[Proof of Theorem~\ref{thm:main}(ii)]
Set \(s=s_m\) as in Lemma~\ref{lem:quant} and \(b=\lfloor n/s\rfloor\). Then \(s\le\sqrt m\le n\), and the outer formula has at most \(m\) terms since every term is nonempty.
Let \(f_{\rm out}\) denote the outer function. Replace variable \(i\) of the outer formula by the conjunction of block \(i\) of \(b\) fresh bits, using the same block at every occurrence. After flattening, the term count is unchanged. The occurrence count may grow. Ignore any unused bits. A conjunction costs \(\Theta(\sqrt b)\) queries~\cite{bbht,searchlb}. For a direct decision lower bound in~\eqref{eq:adv}, take one all-ones row against the \(b\) columns of weight \(b-1\), with every entry equal to one. Its norm is \(\sqrt b\) and each bit mask has norm one. Since \(b\ge n/(2s)\) and \(s\ge\sqrt m/2\) eventually, we have
\[
 \frac{s\sqrt b}{\sqrt n\,m^{1/4}}\ge \sqrt{\frac{s}{2\sqrt m}}\ge\frac12.
\]
Composition therefore gives
\[
 \frac{Q_2(f_{\rm out}\circ {\rm AND}_b)}{\sqrt n\,m^{1/4}}
 \ \ge\ c\,\frac{Q_2(f_{\rm out})}{s}
 \ \ge\ 2^{-(1/2+o(1))L(m)}
\]
for an absolute \(c>0\), absorbing fixed factors in the exponent. Thus the fraction of the linear query cost retained by the outer function becomes the fraction of \(P\) retained after substitution.
\end{proof}

The case \(m=n\) uses blocks of length about \(\sqrt n\), yielding the lower bound in~\eqref{eq:linear}. At \(m=n^2\) the blocks have length one for large \(n\). The resulting lower bound approaches the linear exponent but leaves a vanishing fraction of \(n\). We next show why some loss is necessary even for arbitrary width.

\section{A sublinear bound at exponent two}\label{sec:upper}
In this proof of Theorem~\ref{thm:formula}(ii) we write \(n\) for the input length and \(m\) for the term budget. We return to arbitrary feasible matrices \(G\) as in Section~\ref{sec:matrix}. In Section~\ref{sec:degree} the desired saving required both \(\sqrt m\) and \(n/\sqrt m\) to diverge. We now work with a different source of slack. A witness must have at least one violated literal on each negative input. A polynomial can distinguish zero violations from all positive counts, provided we control the effective range of these counts.

\subsection{Shifting signs on a satisfied term}
Choose a satisfied term \(j\) for each positive row and use \(G_j,S_j,k_j\) as in Section~\ref{sec:matrix}. By first violation, \(\|G_j\|\le\sqrt{k_j}\).
The bound \(\sqrt{\sum_j k_j}\) can exceed \(n\). To improve it, we implement a polynomial multiplier by sign changes. A single change on all groups is cheap by feasibility. The next lemma estimates the price of choosing different changes for different groups.

For a set \(A\) write \(Z_A\) for the diagonal sign \((-1)^{\sum_{i\in A} x_i}\) on the appropriate input space. Take unit row directions \(u_j\) on the nonempty groups and a unit column direction \(v\). Put
\[
 X_j(A)=u_j^\top Z_A G_j Z_A v .
\]
The difference when toggling \(i\) comes from \(2Z_A(G\circ\Delta_i)Z_Av\). Compression along the disjoint row directions gives
\begin{equation}\label{eq:edge}
 \sum_j |X_j(A)-X_j(A\shift\{i\})|^2\le4 .
\end{equation}

\begin{lemma}\label{lem:phase}
Select the coordinates of \(A\) independently with probabilities \(p_i\le1/2\). For each group fix real coefficients \(\lambda_{jB}\) before sampling, supported on subsets \(B\subseteq S_j\) of size at most \(r\ge1\) using only coordinates with \(p_i\ge p>0\). Suppose their sum is one and their absolute sum at most \(H\). Put \(Y_j(A)=\sum_B\lambda_{jB}X_j(A\shift B)\). Then
\[
 \|\E[X(A)-Y(A)]\|_2\le 2H\sqrt{rn\,p^{-(r-1)}} .
\]
For \(u=\bigoplus_j \sigma_j u_j\) with \(\sum_j \sigma_j^2\le1\), let \(x_i,y_i\) denote squared masses on inputs with bit \(i\) zero under \(u,v\), respectively. Then
\[
 \left|u^\top Gv-\sum_j \sigma_j \E[Y_j(A)]\right|
 \le 2\sum_i p_i\min\{1,\sqrt{x_i}+\sqrt{y_i}\}
       +2H\sqrt{rn\,p^{-(r-1)}}.
\]
\end{lemma}
\begin{proof}
Order each \(B\), and let \(B_{<i}\) denote its part preceding \(i\). Write \(D_iX_j\) for the edge difference in~\eqref{eq:edge}. Telescoping and Cauchy--Schwarz give
\[
 |X_j(A)-Y_j(A)|^2
 \le Hr\sum_B|\lambda_{jB}|\sum_{i\in B}|D_iX_j(A\shift B_{<i})|^2.
\]
Flipping one coordinate in the prefix changes the probability of any outcome by a factor of at most \(1/p\). The shifted law has density at most \(p^{-(r-1)}\) relative to the original law. Apply this bound before summing over \(j\), since the shifts vary with the group. Now \(\sum_{B\ni i}|\lambda_{jB}|\le H\) and~\eqref{eq:edge} applies at a common \(A\). This proves the first inequality by taking a root mean square. To pass from the empty set to \(A\), each toggle in the scalar pairing costs at most two by feasibility. Splitting the mask according to which bit is zero also bounds it by \(2(\sqrt{x_i}+\sqrt{y_i})\). Average along the path and apply the first estimate.
\end{proof}

\paragraph{The residual after averaging.}
Let \(D_j\subseteq S_j\) contain the coordinates used for the shifts, and choose the coefficients from a degree-\(r\) polynomial \(R\) with \(R(0)=1\) by expanding on the Boolean cube
\[
 R(|b|)=\sum_{B\subseteq D_j}\lambda_{jB}(-1)^{\sum_{i\in B} b_i}.
\]
Multilinearization gives the degree constraint. The coefficients sum to one. Choose \(H=\max_j\sum_B|\lambda_{jB}|\) in Lemma~\ref{lem:phase}. For an integer \(W\ge\max_j|D_j|\), Parseval and Cauchy--Schwarz give
\begin{equation}\label{eq:H}
 H\le \max_{0\le l\le W,\ l\in\mathbb Z}|R(l)|
       \left(\sum_{i=0}^{\min(r,W)}\binom Wi\right)^{1/2}.
\end{equation}
On group \(j\) each bit in \(S_j\) is fixed. Let \(m_j(y)\) denote the column multiplier
\begin{equation}\label{eq:mult}
 R(T_j)\prod_{i\in S_j:\ x_i\ne y_i}(1-2p_i),
 \qquad T_j=|\{i\in D_j:x_i\ne y_i\}|,
\end{equation}
where \(x,y\) here denote the row and column inputs. Indeed the shifts contribute the polynomial at the disagreement vector on \(D_j\), while each independently sampled bit in \(S_j\) contributes its mean sign. With \(A'=A\setminus S_j\), independence gives the matrix identity
\[
 \E[Y_j(A)]=u_j^\top
 \E_{A'}[Z_{A'}G_j Z_{A'}]\,\operatorname{diag}_y(m_j(y))v .
\]
The left and right signs outside \(S_j\) are orthogonal matrices, so convexity bounds the norm of the middle average by \(\|G_j\|\). If \(|m_j(y)|\le\delta\) uniformly, Cauchy--Schwarz against \((\sigma_j)_j\) bounds the residual by \(\delta\sqrt{\sum_j k_j}\). This uses a diagonal operator on each group, preserving the bound for signed matrices.

\subsection{A discrete polynomial at an endpoint}
\begin{gridpoly}
For integers \(1\le r\le w\), define \(R_{w+1}=0\) and
\[
 R_s=\frac{(w!)^2}{(w-s)!(w+s)!}\qquad(0\le s\le w).
\]
There is a real polynomial \(P\) of degree at most \(r\) with
\[
 P(0)=1,\qquad
 \sum_{t=1}^w P(t)^2=\frac{R_{r+1}}{1-R_{r+1}},\qquad
 R_{r+1}\le \exp\left(-\frac{(r+1)^2}{w+r+1}\right). 
\]
\end{gridpoly}
\begin{proof}
Write \((t)_{\underline s}=t(t-1)\cdots(t-s+1)\), with value one for \(s=0\). For the forward difference \(\Delta f(t)=f(t+1)-f(t)\) set
\[
 f_s(t)=(t)_{\underline s}(w+s-t)_{\underline s},\qquad
 g_s(t)=\Delta^s f_s(t).
\]
The degree of \(g_s\) is \(s\), its leading coefficient is \((-1)^s(2s)!/s!\), and \(g_s(0)=s!(w)_{\underline s}\). For any polynomial \(h\), expanding the forward differences and shifting indices gives
\[
 \sum_{t=0}^w g_s(t)h(t)
 =(-1)^s\sum_{t=s}^{w} f_s(t)\nabla^s h(t),
 \quad \nabla h(t)=h(t)-h(t-1).
\]
Boundary terms vanish since \(f_s\) is zero at \(0,\ldots,s-1\) and \(w+1,\ldots,w+s\). Thus \(g_s\) is orthogonal to every lower degree for counting measure on \(0,\ldots,w\). Taking \(h=g_s\) gives
\[
 \|g_s\|_2^2=(2s)!(s!)^2
 \sum_{t=s}^w\binom ts\binom{w+s-t}s
 =(2s)!(s!)^2\binom{w+s+1}{2s+1},
\]
where the binomial identity counts subsets by their middle element. Consequently \(g_s(0)^2/\|g_s\|_2^2=R_s-R_{s+1}\). The orthogonal projection \(U(t)=\sum_{s=0}^r g_s(0)g_s(t)/\|g_s\|_2^2\) of the indicator at zero satisfies \(\|U\|_2^2=U(0)=1-R_{r+1}\). Normalize \(P=U/U(0)\). For \(r<w\), \(R_{r+1}=\prod_{s=0}^r(1-(2s+1)/(w+s+1))\), proving the exponential bound by \(1-z\le e^{-z}\). For \(r=w\) the error is exactly zero.
\end{proof}

When \(R_{r+1}\le1/2\), the polynomial has modulus at most one on the integer grid. For a real argument \(T>w\), interpolate at \(0,a,\ldots,ra\) with \(a=\lfloor w/r\rfloor\ge w/(2r)\). Summing the absolute Lagrange weights gives
\begin{equation}\label{eq:grow}
 |P(T)|\le(T/a)^r 2^r/r!\le(4eT/w)^r .
\end{equation}

\begin{shortcase}
For \(m\le n^2(\ln n)^c\) and width at most \(C\ln n\), with fixed \(C>0,c\ge0\), one has \(Q_2(f)\le n\exp(-\Omega_C((\ln n)^{1/3}))\).
\end{shortcase}
\begin{proof}
Put \(t=\ln n,\ w=\lceil Ct\rceil,\ r=\lfloor t^{2/3}/4\rfloor,\ p_i=p=e^{-t^{1/3}}\). Use the endpoint polynomial on the whole witness in Lemma~\ref{lem:phase}. The initial cost is at most \(2np\). Since \(\sum_{i\le r}\binom wi\le(ew/r)^r\), the natural logarithm of the bound for the shift cost is at most \(t/2+t/8+o(t)\). The binomial bound follows by inserting weights \((r/w)^i\ge(r/w)^r\). Every column violates a literal, so the residual costs at most \(\sqrt{mw}\exp(-\Omega_C(t^{1/3}))\) by~\eqref{eq:mult} and the first-violation bound. Take a pair of top singular vectors to conclude.
\end{proof}

\subsection{Reducing the width}
For unrestricted width first lift signs as in Section~\ref{sec:matrix}. Reset \(n\) to the doubled input length and keep the original budget \(m\). We use Lemma~\ref{lem:width} with parameters chosen below. After paying~\eqref{eq:long}, we need only bound one short block. Its rows need not include all positive inputs. Its columns falsify every remaining term.

\paragraph{Accounting on a short block.}
Fix top unit singular vectors of the remaining block \(G\) with pairing \(\|G\|\). At any subsequent common node let \(\mu,\nu\) denote the original squared masses reaching it. Stop at zero product. Write \(x_i,y_i\) for conditional zero probabilities on the two sides. The two first-disagreement rectangles cost at most \((\sqrt{x_i}+\sqrt{y_i})\sqrt{\mu\nu}\). The sum of \(\sqrt{\mu\nu}\) over leaves is at most one by disjointness. All costs within a leaf below use normalized restrictions, then receive this weight.

\subsection{Charging splits to the distribution of witnesses}
The bound for logarithmic width used one probability for every bit. Here a witness can be much longer than the grid on which the polynomial is small. We use larger probabilities on positions shared by substantial witness mass. These probabilities damp the polynomial beyond the grid in~\eqref{eq:mult}. To keep the initial cost in Lemma~\ref{lem:phase} small, we first split on any such position with appreciable zero probability.

\begin{proof}[Proof of Theorem~\ref{thm:formula}(ii)]
Set \(t=\ln n\), \(z=\ln t+\ln(1+m/n^2)\) and assume \(z=o(t)\).
Write \(h=\ln(t/z)\) and put
\[
 r=\lfloor t/(100h)\rfloor,\quad b=z/r,\quad
 \beta=10^4 b,\quad w=\lfloor r^2/(100z)\rfloor,\quad
 W=\lceil z/b^3\rceil,\quad K=n^2 b^3 .
\]
As \(t/z\to\infty\), we have \(b\sim100h e^{-h}\to0\), \(1/t\le b\), \(\beta<1/2\) eventually, \(w\sim z/(100b^2)\), \(W/r\sim b^{-2}\) and \(W/w\sim100/b\). In particular \(r<2w<W\le O(t^4)\). Since \(\ln(1+mW/K)=O(z)\),~\eqref{eq:long} costs \(O(nb^{3/2})\).

At a short block \(G\), give every row a permanent satisfied witness. We now choose the high bits by their mass under the left singular vector. Use the same fixed pair of vectors at every descendant, with \(\mu,\nu,x_i,y_i\) as above. Stop at zero mass product or when \(\nu>10^4\mu\). The total contribution in the latter case is at most \(\|G\|/100\) since there \(\sqrt{\mu\nu}<\nu/100\).

\paragraph{The split rule.}
At an active node use only unqueried positions in each \(S_j\). Write \(a_j\) for the fraction of row mass assigned to \(j\). Set \(m_*=\max(m,n^2)\), \(M=K/W\) and \(l=1/(10^4m_*)\). Call a group medium when \(l\le a_j\le1/M\). For each unqueried bit \(i\) put
\[
 d_i=\sum_{j\ {\rm medium}:\ i\in S_j}a_j.
\]
A bit is high when \(d_i\ge w/(10^4n)\). Split on any such bit with \(\max(x_i,y_i)>\beta\) until none qualifies. Recompute the masses after each split. Previously queried positions can be removed since both inputs agree there.

Write \(D=\max(x_i,y_i)\). The difference between the parent weight \(\sqrt{\mu\nu}\) and the sum of the two child weights, divided by the parent weight, is
\[
  1-\sqrt{x_i y_i}-\sqrt{(1-x_i)(1-y_i)}
  \ge \tfrac12(\sqrt{x_i}-\sqrt{y_i})^2 .
\]
If \(D>4\min(x_i,y_i)\), the right side is at least \(D/8\). The normalized cost is at most \(2\sqrt D\), so it is at most \(16/\sqrt\beta\) times the normalized drop. Since every drop is nonnegative and the root weight is one, these splits cost \(O(1/\sqrt\beta)\) in total. For the others \(x_i\ge\beta/4\).

\paragraph{Truncating the entropy.}
Use the convex function \(\Phi\) with \(\Phi(0)=\Phi'(0)=0\) obtained by integrating twice the function \(s^{-1}\ind[l/2\le s\le 2/M]\). Then
\[
 0\le\mu\sum_j\Phi(a_j)\le \mu\ln(4/(Ml))=O(z)\mu .
\]
Indeed \(M\asymp n^2 b^6/z\), and \(\ln(1/b)\le h\le z\). Give a node with zero row mass potential zero. Include every child with positive row mass in the potential sum, even when its column mass is zero and it stops immediately. The sum on the children is at least the parent potential. Here the witness label is permanent even when its group leaves the medium range. Conditional row masses average back to \(a_j\), so subtracting the tangent at \(a_j\) from each summand leaves the increase unchanged. On a zero answer, every medium witness through \(i\) disappears. Its remainder is
\[
 \Phi(0)-\Phi(a_j)+a_j\Phi'(a_j)
 =\int_0^{a_j}s\Phi''(s)\,ds\ge a_j/2.
\]
Thus the increase is at least \(\mu x_i d_i/2\). Since \(\sqrt{\mu\nu}\le100\mu\), the cost of each balanced split is \(O(\mu\sqrt{x_i})=O(\mu x_i d_i\, n/(w\sqrt\beta))\). The leaf row masses sum to one, so the total increase is \(O(z)\). Telescoping over the entire tree bounds their cost by \(O(nz/(w\sqrt\beta))=O(nb^{3/2})\).

\paragraph{Terminal groups.}
At the remaining leaves work in normalized units. Groups above the medium range number at most \(M\) and cost at most \(\sqrt{MW}=\sqrt K\) by first violation. The groups below it have mass at most \(10^{-4}\). The medium groups containing more than \(w\) low positions also have mass at most \(10^{-4}\), since \(\sum_{i\ {\rm low}} d_i\le w/10^4\). Together these two small row sets cost at most \(\sqrt{2/10^4}\|G\|\).

Restrict the normalized row vector to the remaining groups without renormalizing. In Lemma~\ref{lem:phase} use \(\sigma_j=\sqrt{a_j}\) for the retained groups and zero otherwise, taking \(u_j\) along each nonzero row restriction. Thus \(\sum_j\sigma_j^2\le1\). The zero masses in this restriction are bounded above by the pre-restriction zero probabilities. Use the whole remaining support of each witness for the shifts. Give queried bits rate zero and set the other rates to \(\beta\) on high bits and \(b^{3/2}\) on low bits. The initial cost is \(O(n\beta^{3/2}+nb^{3/2})\), since both zero probabilities on every remaining high bit are at most \(\beta\). Use the endpoint polynomial on the grid through \(2w\). By~\eqref{eq:H} and~\eqref{eq:grow} the shift costs at most
\[
 2\sqrt{rn}\ b^{-3(r-1)/4}(2eW/w)^r(eW/r)^{r/2}.
\]
Since \(\ln(1/b)\le h\), \(\ln(W/w)\le h+O(1)\) and \(\ln(W/r)\le 2h+O(1)\), the natural logarithm of this bound is at most \(t/2+(11/4)rh+O(r+\ln r)<3t/4\) eventually.
For \(1\le T_j\le 2w\) the multiplier in~\eqref{eq:mult} is at most \(e^{-10z}\) in modulus since \((r+1)^2/(2(2w+r+1))\sim25z\). If \(T_j>2w\), at least half the violations are high, so the bound is
\[
 (2eT_j/w)^r e^{-\beta T_j}\le e^{-10z}.
\]
Indeed \(\beta w\sim100r\), and the expression decreases beyond \(2w\). Zero violations are impossible. The residual costs at most \(\sqrt{mW}e^{-10z}=o(nb^{3/2})\), using \(m\le n^2 e^z,\ W=O(t^4),\ z\ge\ln t\). The unbalanced splits and the shift bound are also negligible since \(\beta^{-1/2}+n^{3/4}=o(nb^{3/2})\) by \(b\ge 1/t\). Summing with leaf weights gives
\[
 \|G\|\le O(nb^{3/2})+(0.01+\sqrt{2/10^4})\|G\|.
\]
After absorption, the bound on each short block and the cost in~\eqref{eq:long} are both \(O(nb^{3/2})\). Equation~\eqref{eq:adv} gives the claimed rate since \(b\sim100z\ln(t/z)/t\). Doubling the input size changed \(t,z\) by \(O(1)\) and \(\ln(t/z)\) by \(o(1)\), so the same order holds in the original variables. For \(m\le n^2(\ln n)^c\), use \(z=O_c(\ln t)\) and \(\ln(t/z)\le\ln t\).
\end{proof}

In particular, for each fixed \(c>0\) some \(\eta(c)>0\) forces any DNF requiring at least \(cN\) queries to have more than \(N^{2+\eta(c)}\) terms for all sufficiently large \(N\). Otherwise choose increasing \(N_j\) with at most \(N_j^{2+1/j}\) terms and at least \(cN_j\) queries. Filling the other lengths by one literal contradicts Theorem~\ref{thm:formula}(ii).

\section{Consequences for verification and fixed depth}\label{sec:apps}
The two applications use disjoint blocks in opposite ways. For verification, each column of an unknown matrix gives a formula on a separate input. For circuits, a hard formula provides the rule for combining the outputs of smaller circuits.

\subsection{Boolean matrix product verification with a public factor}\label{sec:product}
For Boolean \(r\times r\) matrices, write \(A\bullet B\) for their product with disjunction and conjunction in place of addition and multiplication. Let \(V_r\) denote the largest query complexity, over all public matrices \(A\), of deciding \(A\bullet B=C\) with bit queries to \(B\) and \(C\). Write \(V_r^1\) for the corresponding maximum when \(C\) is fixed to the all-ones matrix. The connection in Childs, Kimmel and Kothari~\cite[Section~5.1]{CKK} works in both directions for this fixed target. Allowing queries to the target adds a second type of mismatch.

\begin{corollary}\label{cor:product}
For positive integers \(r\),
\[
 V_r^1\le V_r=O\!\left(\sqrt r\,\bigl(F(2r,r)+r^{2/3}\bigr)\right),
 \qquad \sqrt r\,F(r,r)=O(V_{2r}^1).
\]
In particular, as \(r\to\infty\),
\[
 r^{5/4}2^{-(1/2+o(1))L(r)}
 \le V_r^1\le V_r
 =O\!\left(\frac{r^{5/4}}{\sqrt{\log^*\sqrt r}}\right)=o(r^{5/4}).
\]
With query access to both factors, verification requires \(\Omega(r^{5/4})\) queries even for the all-ones target~\cite[Theorem~1.2 and equation~(3.4)]{BMPV}.
\end{corollary}
\begin{proof}
Fixing the target gives \(V_r^1\le V_r\). In a query superposing the two matrices, route the target branch to a dummy query of \(B\) with answer qubit \((\ket0+\ket1)/\sqrt2\), which is invariant under a bit flip. Apply the public target answer on that branch and undo the routing. This uses just one query.

Fix \(A\) and consider one column \(b\) of \(B\) and the corresponding column \(c\) of \(C\). An entry claimed to be one can be zero precisely when
\[
 \bigvee_{i=1}^r\left(c_i\land\bigwedge_{k:A_{ik}=1}\neg b_k\right)=1.
\]
This costs at most \(F(2r,r)\) queries. In the other direction, a mismatch occurs if \(b_k=1\) and \(c_i=0\) for some public edge \(A_{ik}=1\). This is graph collision on \(2r\) vertices.

For completeness the latter test costs \(O(r^{2/3})\) by the prefix argument of Lemma~\ref{lem:leaf}. Take all \(M=2r\) singleton cells on the inputs \(b_k,1-c_i\), prefix length \(u=\lceil M^{2/3}\rceil\), and the two endpoints of an edge as its required cells. Each singleton disagreement mask has norm at most one by feasibility. We use the finite level calculation directly with this \(M\). The prefix levels together cost at most \(u\). The residual vanishes since a negative column cannot agree on a marked edge. The completion levels with \(\ell=0,1\) cost at most \(\sqrt M\) and \(\sqrt{2M\binom M{u+1}/\binom M u}\le\sqrt2 M/\sqrt u\), respectively, omitting unavailable levels. This uses the level estimates before the common upper bound in \eqref{eq:cell}. A query to a complemented bit needs one query.

For an empty edge set the second test is constant. Amplify each test to error at most \(1/6\) and take their disjunction. Verification is the negation of the disjunction of \(r\) identical column mismatch functions on disjoint inputs. Boolean block composition~\cite[Theorem~1.5]{Reichardt} gives the upper bound with a factor \(O(\sqrt r)\). With \(Y_r=\log^*\sqrt r\), Theorem~\ref{thm:main}(i) gives \(V_r=O(r^{5/4}/\sqrt{Y_r})\) as \(r\to\infty\), since the second test contributes only \(O(r^{7/6})\).

Conversely start with a DNF attaining \(F(r,r)\). This function is nonconstant since a single literal is admissible for every \(r\ge1\). Replace each sign by a separate variable as in Section~\ref{sec:matrix}. The resulting monotone function on \(2r\) inputs has query complexity at least \(F(r,r)\) by restriction to complementary pairs. Make the supports of its terms the rows of a public \(2r\times2r\) matrix, repeating a row to fill unused positions. For a vector \(b\), the test \(A\bullet b=\mathbf1\) is the negation of this DNF on \(1-b\). Taking the conjunction over \(2r\) independent columns and applying block composition proves the lower bound for \(V_{2r}^1\). For odd \(r\ge3\) use the same construction with \(\lfloor r/2\rfloor\) original variables and \(r\) independent columns. Repeat public rows to reach \(r\) rows and append an all-zero column to \(A\). No support contains the extra position. Thus
\[
 V_r^1\ \ge\ c\sqrt r\,F(\lfloor r/2\rfloor,\lfloor r/2\rfloor)
 \ge r^{5/4}2^{-(1/2+o(1))L(r)}
\]
for an absolute \(c>0\) and all sufficiently large \(r\), by Theorem~\ref{thm:main}(ii), since \(L(\lfloor r/2\rfloor)\sim L(r)\). The lower bound with two queried factors in~\cite{BMPV} holds even with \(B=A^\top\).
\end{proof}

\subsection{Composing at fixed depth}\label{sec:fixed}
\begin{proof}[Proof of Theorem~\ref{thm:depth}]
We follow the gate-merging argument of Childs, Kimmel and Kothari~\cite[Lemmas~3 and~4]{CKK}. Taking the dual \(1-f(1-x)\) preserves query complexity, monotonicity and gate count, while exchanging conjunctions and disjunctions.

For depth one take the conjunction of all \(n\) bits, with query complexity \(\Theta(\sqrt n)\). Suppose the claim holds at depth \(d-1\). Put
\[
 s=2\lfloor\sqrt n/2\rfloor,\qquad b=\lfloor n/s\rfloor .
\]
Use the DNF of Lemma~\ref{lem:quant} with budget \(m=n\) as the outer function and a copy of the depth-\((d-1)\) function on each of \(s\) disjoint blocks of \(b\) bits, ignoring the remaining bits. Choose the inner circuit to end in a conjunction. Merge each such conjunction into all the bottom conjunctions of the DNF using its output. This gives depth at most \(d\) and
\[
 O_d(sb)+O(n)=O_d(n)
\]
gates since \(sb\le n\) and the outer formula has at most \(n\) terms. The gates feeding a removed output are shared among all its uses. At depth two these incoming wires come directly from input bits.

Here \(s=\Theta(\sqrt n)\), \(b=\Theta(\sqrt n)\) and \(L(b)\le L(n)\). With \(\alpha=1-2^{-(d-1)}\), composition gives the lower bound
\[
 s b^\alpha 2^{-O_d(L(n))}
 \ \ge\ n^{(1+\alpha)/2}2^{-O_d(L(n))}.
\]
Since \((1+\alpha)/2=1-2^{-d}\), this proves the induction. At depth two the resulting circuit is itself a monotone DNF with \(O(n)\) terms.
\end{proof}

\section{The remaining gap}\label{sec:questions}
The same normalization exposes the open questions at both scales. Write \(R(n,m)=F(n,m)/(\sqrt n\,m^{1/4})\) for \(m\le n^2\). For \(m=n\) and \(m=n^2\), we know that \(R\) vanishes and that \(1/R\) grows more slowly than every fixed positive power of \(n\). The bounds leave open whether the losses at these two scales have the same order.

\paragraph{How much can sharing save at linear size?}
Can one prove \(F(n,n)=O(n^{3/4}/(\ln n)^\alpha)\) for some fixed \(\alpha>0\)? The tower in our bound arises since the precision needed for one observation determines the next degree threshold. Equation~\eqref{eq:bands} gives the optimal uniform error away from the empty set for linear combinations of the nonempty omission tests normalized to equal one at the empty set. It leaves open whether a different observation can handle several degree intervals at once. For instance, can one locate repeated sets of blockers cheaply enough to estimate the remaining terms within the same query budget?

\paragraph{Can quadratic size support a polylogarithmic loss?}
The normalized composition estimate in Section~\ref{sec:circuit} links the two scales. A larger lower bound on the fraction of \(s\) queries forced by a quadratic-size formula on \(s\) bits would improve the fraction of \(n^{3/4}\) attained at \(n\) terms. For example, suppose there is a monotone outer formula on \(s\) bits with \(s^2(\ln s)^A\) terms and query cost \(\Omega(s/(\ln s)^B)\) for fixed \(A,B\ge0\). Take \(s=\lfloor\sqrt n/(\ln n)^{A/2}\rfloor\) to obtain a loss of order at most \((\ln n)^{A/4+B}\). Theorem~\ref{thm:formula}(ii) requires \(B\ge3/2\). The logarithmic-width bound of Section~\ref{sec:upper} further shows that such an outer formula must have width growing faster than \(\log s\). Can wider terms realize a polynomial in \(\ln s\) as the only loss at quadratic size?

\paragraph{Methodology.}
OpenAI Codex (GPT-6) assisted with mathematical development, proof construction, literature searches, drafting and revision. Separate Codex reviews reconstructed the matrix bounds, sampling arguments, induction, local tests, phase shifts and entropy estimates, including the dependencies among these proofs in the combined manuscript. Python scripts checked finite instances of the matrix restrictions, cutoff identities, polynomial projections and parameter inequalities.

\end{document}